\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=26mm,top=25mm,bottom=26mm,headheight=14pt,headsep=9pt]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\definecolor{ink}{RGB}{22,57,85}
\definecolor{sky}{RGB}{120,170,215}
\definecolor{sand}{RGB}{226,160,96}
\definecolor{mist}{RGB}{233,241,248}
\tikzset{every picture/.style={line cap=round}}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdftitle={The sharp constant for reducing quantum state discrimination to pairs},
  pdfauthor={Mohan Kolli}]{hyperref}
\usepackage{orcidlink}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\err}{\operatorname{err}}
\newcommand{\Eopt}{E_{\mathrm{opt}}}
\newcommand{\Epg}{E_{\mathrm{pg}}}
\newcommand{\Esq}{E_{\mathrm{sq}}}
\newcommand{\nm}[1]{\lVert#1\rVert}

\newcommand{\sect}[1]{\section[#1]{\color{ink}#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries\color{ink} The sharp constant for reducing\\[2pt] quantum state discrimination to pairs\par}
\vspace{11pt}
{\large Mohan Kolli\,\orcidlink{0009-0008-0270-2045}}\\[3pt]
{\small\href{mailto:mohan@atemporalresearch.org}{\texttt{mohan@atemporalresearch.org}}}\\[3pt]
{\small 26 December 2026}
\end{center}
\setlength{\abovedisplayshortskip}{6pt plus 2pt}

\begin{abstract}
One of $N$ known mixed quantum states is given with known prior probabilities. Let $E$ be the least error in identifying it, and let $p$ be the sum, over all pairs of states, of the least error in telling the two states of the pair apart, each weighted with its prior probability. Audenaert and Mosonyi conjectured in 2014 that $E\le c\,p$ with a constant $c$ that depends on $N$ only. In 2026 Lee and Lami proved $E\le4p$ and asked for the best constant for each fixed $N$. We prove $E\le C_Np$ with $C_N=(1+\sqrt{1-2/N})^2$ for every $N\ge2$, for all states in finite dimension and all priors. The states of a regular simplex show that no smaller constant is possible. For $N\ge5$ the proof constructs an explicit certificate. It ends with the positivity of eight polynomials in two variables, which we check in exact arithmetic. For three states we obtain the set of all pairs $(p,E)$, a quadrilateral, and for every $N$ the largest $E$ for all small and all large $p$. For every $N$ we also show that $E$ and the error of the pretty good measurement are at most $u/(1+u)$ with $u=4p\,(1-\frac p{N-1})$, and we characterize the states for which equality holds. For the pretty good measurement the constant $C_N$ is too small for every $N\ge3$. The bound $E\le C_Np$ for every $N$, the result for three states and most of the other inequalities are verified in Lean.
\end{abstract}

\sect{Introduction}\label{sec:intro}

\paragraph{The problem.}
A quantum system with state space $\C^d$ is in one of the states $\rho_1,\dots,\rho_N$, and in the state $\rho_i$ with probability $w_i$. We write $A_i=w_i\rho_i$ and call these positive semidefinite matrices \emph{weighted states}. So $\sum_i\Tr A_i=1$ unless we say otherwise. A measurement with $N$ outcomes is a family of matrices $M_i\ge0$ with $\sum_iM_i=1$. If the outcome $i$ is taken as the guess $\rho_i$, the guess is wrong with probability $\sum_i\Tr A_i(1-M_i)$. We denote the minimum over all measurements by $\Eopt$.

For two weighted states $A$ and $B$ the minimum is known from the work of Holevo and Helstrom \cite{holevo,helstrom},
\begin{equation}\label{helstrom}
 \err(A,B)=\min_{0\le M\le1}\bigl(\Tr A(1-M)+\Tr BM\bigr)=\tfrac12\bigl(\Tr(A+B)-\nm{A-B}_1\bigr),
\end{equation}
where $\nm Z_1=\Tr(Z^*Z)^{1/2}$ is the trace norm. For three or more states no general closed formula is known. A natural question is therefore how well the \emph{pair sum}
\[
 p=\sum_{i<j}\err(A_i,A_j)
\]
controls $\Eopt$. One direction is easy. We write $Z_+$ for the positive part of a self-adjoint matrix $Z$. For every $k$ the matrix $H=A_k+\sum_{j\ne k}(A_j-A_k)_+$ satisfies $H\ge A_i$ for all $i$. So the success probability $\sum_i\Tr A_iM_i$ of a measurement is at most $\Tr H$, and therefore
\[
 \Eopt\ge\sum_{j\ne k}\bigl(\Tr A_j-\Tr(A_j-A_k)_+\bigr)=\sum_{j\ne k}\err(A_j,A_k).
\]
This is a bound of Qiu and Li \cite[arXiv version, Theorem~7]{qiuli}. The mean over $k$ is the bound
\begin{equation}\label{lower}
 \Eopt\ge\frac{2p}N
\end{equation}
of Loubenets \cite[Theorem~3]{loubenets}. It improves the bound $p/(N-1)$ in \cite{qiu,am}. Havas, Lin and Rosnes found \eqref{lower} again \cite[Theorem~3]{havas}. For equally likely states Weiner proved a stronger inequality with the edges of a spanning tree \cite[Corollary~2.4]{weiner}. For probability distributions \eqref{lower} is known, see \cite[(8)]{sekeh} and the references there. Equality in \eqref{lower} holds for $A_i=\frac\lambda N|0\rangle\langle0|+\frac{1-\lambda}N|i\rangle\langle i|$ with $0\le\lambda\le1$, so \eqref{lower} is best possible for every possible value of $p$.

In the other direction Audenaert and Mosonyi conjectured in 2014 that $\Eopt\le c\,p$ with a constant that depends on $N$ only, and their numerical experiments suggested $c=4$ \cite[Conjecture~2.3]{am}. (In their notation the constant is $4(N-1)$, because they divide the pair sum by $N-1$.) The first bounds of this kind used fidelities. Barnum and Knill \cite{bk} bounded the error of the pretty good measurement by the sum of the pairwise fidelities over all ordered pairs. For pure states there is a bound with the squares of the overlaps. It is due to Hausladen, Jozsa, Schumacher, Westmoreland and Wootters \cite{hjsww} for equally likely states and to Hayden, Leung and Smith \cite{hls} in general. Cheng and Liu proved $\Eopt\le8p$ \cite{cl}. Lee and Lami proved
\begin{equation}\label{four}
 \Eopt\le\Epg\le4p,
\end{equation}
where $\Epg$ is the error of the pretty good measurement, which we define below \cite{ll}. For many copies of the states such bounds recover the optimal exponential rate, which was conjectured by Nussbaum and Szko\l a \cite{ns} and found by Li \cite{li}. Lee and Lami also show that the factor $4$ is best possible for all $N$ together. For fixed $N$ their example, the states of a regular simplex, shows that the constant for $\Eopt$ is at least
\begin{equation}\label{CN}
 C_N=\Bigl(1+\sqrt{1-\tfrac2N}\Bigr)^2 .
\end{equation}
The first values are $C_2=1$, $C_3=(4+2\sqrt3)/3=2.488\ldots$ and $C_4=(3+2\sqrt2)/2=2.914\ldots$ Lee and Lami leave the determination of the best constant for each fixed $N$ as an open problem \cite[p.~3]{ll}.

For commuting matrices, that is, for probability distributions, the question is easy, and the best constant is $1$ for every $N$. Let $a_1\ge a_2\ge\dots\ge a_N$ be the ordered weights at one point. This point contributes $\sum_ja_j-a_1$ to the least error and $\sum_j(j-1)a_j$ to the pair sum. So $\Eopt\le p$, with equality if only two of the matrices are not zero. This bound is known as well, see \cite[(8)]{sekeh}, for equally likely states \cite[Theorem~7]{mcs}, and for three states \cite[Proposition~1]{chsaha} and \cite[Corollary~5.4 and (64)]{weiner}. Moreover, for commuting matrices with total trace one the set of all pairs $(p,\Eopt)$ is the convex hull of the points $(\frac{k-1}2,1-\frac1k)$ with $1\le k\le N$. In this case the guessing entropy given the observation is $p+1$. Under the change of coordinates $(p,\Eopt)\mapsto(p+1,1-\Eopt)$ the set becomes the known region of guessing entropy and success probability \cite[Theorem~7]{bcgr}. A constant larger than $1$ is needed only for states that do not commute.

\paragraph{Results.}
Our main result answers the question of Lee and Lami.

\begin{theorem}\label{main}
Let $N\ge2$. All positive semidefinite matrices $A_1,\dots,A_N$ of the same finite size satisfy
\[
 \Eopt\le C_N\,p .
\]
The constant $C_N$ is best possible for every $N$.
\end{theorem}

Both sides are homogeneous, so no condition on the trace is needed. For $N=2$ this is the definition of $p$. That $C_N$ cannot be replaced by a smaller number is shown by the regular simplex, see Section~\ref{sec:equality}. For $N\ge5$ we prove the inequality in Section~\ref{sec:sharp}. The proof writes the least error and a lower bound for the pair sum as linear functions of the same $N$ positive matrices and compares the coefficients by means of an explicit operator $J$. This operator is a function of the block matrix that describes the states and an optimal measurement. In the end two quadratic forms in three and four real variables have to be positive. For $N=3$ and $N=4$ they are not both positive, so this argument does not apply, and Section~\ref{sec:threefour} gives another proof with exact sums of squares.

The next theorem bounds $\Eopt$ for a given value of $p$ from both sides. The lower bound is attained for every $p$, and the upper bound for small and for large $p$. For $N\ge3$ let
\[
 p_N=\frac1{N\,C_N}=\frac12\Bigl(N-1-\sqrt{N(N-2)}\Bigr),\qquad p_N'=\frac12\Bigl(N-1-\sqrt{\tfrac N{N-2}}\Bigr).
\]

\begin{theorem}\label{region}
Let $N\ge3$ and $\sum_i\Tr A_i=1$, and let $r_N=\sqrt{1-\frac2N}$. Then
\begin{equation}\label{regionbounds}
 \frac{2p}N\ \le\ \Eopt\ \le\ \min\Bigl\{C_N\,p,\ \ 1-\frac{1-r_N}{2r_N}\Bigl(C_N-\frac{1+C_N\,p}{N-1}\Bigr),\ \ 1-\frac2N+\frac{2p}{N(N-1)}\Bigr\}.
\end{equation}
For $0\le p\le p_N$ and for $p_N'\le p\le\frac{N-1}2$ the right side is the largest value of $\Eopt$ for the given $p$, over all families of $N$ weighted states in all finite dimensions.
\end{theorem}

The number $\frac{N-1}2$ is the largest possible value of $p$, because $\err(A,B)\le\frac12\Tr(A+B)$. The second upper bound follows from the first one, applied to complementary states. For three states the second bound is $\frac{5-\sqrt3}{12}+\frac{1+\sqrt3}6\,p$, and $p_3=p_3'$. So nothing is left open.

\begin{corollary}\label{three}
Consider all families of three weighted states with $\sum_i\Tr A_i=1$, in all finite dimensions together. The set of their pairs $(p,\Eopt)$ is the quadrilateral with the vertices
\[
 (0,0),\qquad\Bigl(1-\frac{\sqrt3}2,\,\frac13\Bigr),\qquad\Bigl(\frac12,\,\frac12\Bigr),\qquad\Bigl(1,\,\frac23\Bigr).
\]
The set is the same for three equally likely states.
\end{corollary}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=9.6cm,y=8.2cm]
\fill[mist] (0,0) -- (0.133975,0.333333) -- (0.5,0.5) -- (1,0.666667) -- cycle;
\draw[ink!55,->] (0,0) -- (1.07,0) node[below left,font=\small,inner sep=5pt] {$p$};
\draw[ink!55,->] (0,0) -- (0,0.76) node[left,font=\small] {$\Eopt$};
\foreach \x/\l in {0.133975/{$1-\frac{\sqrt3}2$},0.5/{$\frac12$},1/{$1$}} {\draw[ink!55] (\x,0) -- (\x,-0.012) node[below,font=\small,ink] {\l};}
\foreach \y/\l in {0.333333/{$\frac13$},0.5/{$\frac12$},0.666667/{$\frac23$}} {\draw[ink!55] (0,\y) -- (-0.01,\y) node[left,font=\small,ink] {\l};}
\draw[sand,line width=1.3pt,dashed] plot[domain=0:0.113588,samples=60] (\x,{4*\x/(1+4*\x)}) -- (0.133975,0.333333) -- (0.292053,0.430684) -- (0.5,0.5);
\draw[ink,line width=1.4pt,line join=round] (0,0) -- (0.133975,0.333333) -- (0.5,0.5) -- (1,0.666667) -- cycle;
\fill[ink] (0,0) circle (2.2pt);
\fill[ink] (0.133975,0.333333) circle (2.2pt) node[below right,xshift=3pt,font=\small] {trine};
\fill[ink] (0.5,0.5) circle (2.2pt); \draw[ink!40] (0.507,0.485) -- (0.61,0.325); \node[font=\small,ink,below] at (0.65,0.33) {two equal states};
\fill[ink] (1,0.666667) circle (2.2pt) node[above=3pt,font=\small] {three equal states};
\end{tikzpicture}
\caption{Three states. The shaded quadrilateral is the set of all pairs $(p,\Eopt)$ by Corollary~\ref{three}. The dashed line is the smallest upper bound for three equally likely states that we found proved in earlier work. From left to right it consists of $4p/(1+4p)$, which follows from results of Tyson \cite{tyson}, Eriksson \cite{eriksson2} and Lee and Lami \cite{ll}, of the inequality \eqref{newton} of Newton \cite{newton}, and of $\frac{1+p}3$, which is due to Loubenets \cite{loubenets}.}
\label{fig:three}
\end{figure}

The second vertex belongs to the trine, that is, to three equally likely pure states of a qubit at mutual angles of $120^\circ$ on the Bloch sphere. The third vertex belongs to two equal states with probability $\frac12$ each and a third state that never occurs, and the last one to three equal states with probability $\frac13$ each. See Figure~\ref{fig:three}.

For four states we have $C_4=\frac{3+2\sqrt2}2$, and the second bound is $\frac{7-\sqrt2}{12}+\frac{1+\sqrt2}{12}\,p$. The range $p_4<p<p_4'$ that is left open is the interval from $\frac{3-2\sqrt2}2=0.0857\ldots$ to $\frac{3-\sqrt2}2=0.7928\ldots$ There we know the supremum of $\Eopt$ for given $p$ only at $p=\frac{3-\sqrt6}2$, where it is $\frac12$ and attained. Elsewhere it lies in a narrow strip, see Figure~\ref{fig:four} in Section~\ref{sec:open}.

Theorem~\ref{main} can also be stated without states. Suppose that for every pair of states some test is given. The next statement says that one measurement can replace the whole tournament of tests. We think of $F_{ij}$ as the event that the test of the pair $\{i,j\}$ decides against $i$.

\begin{corollary}\label{tournament}
Let $N\ge2$, and let $F_{ij}$ $(1\le i\ne j\le N)$ be positive semidefinite matrices of size $d$ with $F_{ij}+F_{ji}=1$. Then there is a measurement $(M_i)$ with
\[
 M_i\ge1-C_N\sum_{j\ne i}F_{ij}\qquad(1\le i\le N),
\]
and $C_N$ is the smallest number with this property for all $d$ and all such $F_{ij}$.
\end{corollary}

For other measurements and for errors that are not small we have the following results. Let $N\ge2$ and
\[
 u=4p\Bigl(1-\frac p{N-1}\Bigr).
\]
On the interval $0\le p\le\frac{N-1}2$ the number $u$ increases from $0$ to $N-1$, and $2p\le u\le4p$.

We consider two explicit measurements. Let $S=\sum_iA_i$ and $T=\bigl(\sum_iA_i^2\bigr)^{1/2}$. The \emph{pretty good measurement} $S^{-1/2}A_iS^{-1/2}$ was introduced under this name by Hausladen and Wootters \cite{hw}. The \emph{square measurement} is $T^{-1}A_i^2T^{-1}$. For pure states it goes back to Holevo \cite{holevo2}, and Tyson \cite{tyson} studied it for mixed states. Inverses are taken on the support of $S$, which is also the support of $T$. Outside the support a measurement may be completed in any way. We denote the errors by $\Epg$ and $\Esq$.

\begin{theorem}\label{measurements}
For weighted states with $\sum_i\Tr A_i=1$,
\[
 \Eopt\le\Esq\le1-(\Tr T)^2\le\frac u{1+u}\qquad\text{and}\qquad\Epg\le\frac u{1+u}.
\]
\end{theorem}

The second inequality is due to Tyson \cite[Theorems~9 and~10]{tyson}. The bound $u/(1+u)$ is at most $1-\frac1N$, which is the error of guessing one of $N$ equally likely states. It equals this value only for $p=\frac{N-1}2$, that is, when all $A_i$ are equal.

For errors above $1-\frac2N$ there are better bounds.

\begin{proposition}\label{dual}
Let $\sum_i\Tr A_i=1$ and $\theta=1-\frac{2p}{N-1}$. Then
\[
 \Eopt\le1-\biggl(\frac{\theta\sqrt{N-1}+\sqrt{(N-1)\,\theta^2+4N}}{2N}\biggr)^{\!2} .
\]
For $N\ge3$ equality holds for $A_i=\frac1{N(N-2)}(1-P_i)$, where $P_1,\dots,P_N$ are the projections of rank one onto the vertices of the regular simplex in dimension $N-1$.
\end{proposition}

This follows from Theorem~\ref{measurements} for the matrices $H-A_i$, where $H$ is an optimal matrix in the dual problem. These matrices are known as complementary states \cite{bae}. Another bound is elementary. The best test of the pair $i,j$ is a measurement with only two outcomes. It fails with the probability $1-\Tr(A_i+A_j)+\err(A_i,A_j)$. The mean over all pairs is
\begin{equation}\label{random}
 \Eopt\le1-\frac2N+\frac{2p}{N(N-1)}=1-\frac1N-\frac\theta N ,
\end{equation}
which is due to Loubenets \cite[Theorem~2]{loubenets}. Equality holds for $N$ equal states with probability $\frac1N$ each, and for $N-1$ equal states with probability $\frac1{N-1}$ each and one state with probability zero. Direct sums of families give convex combinations of the pairs $(p,\Eopt)$, as we explain in Section~\ref{sec:region}. So \eqref{random} is best possible for $\frac{N-2}2\le p\le\frac{N-1}2$.

The three bounds are easy to compare. With $t=N(1-\Eopt)-1$ they are equivalent to
\begin{equation}\label{threebounds}
 (N-1)\,\theta^2\le\frac{Nt}{1+t},\qquad(N-1)\,\theta^2\le\frac{Nt^2}{1+t},\qquad\theta\le t .
\end{equation}
So the first one is the strongest for $t\ge1$, the second one for $\frac1{N-1}\le t\le1$ and the third one for $t\le\frac1{N-1}$. In terms of $p$ the smallest of the three bounds is
\begin{equation}\label{pieces}
\begin{aligned}
 &u/(1+u)&&\text{for }p\le\tfrac12\Bigl(N-1-\sqrt{\tfrac{N(N-1)}2}\Bigr),\\
 &\text{the bound in Proposition~\ref{dual}}&&\text{between these two numbers},\\
 &\text{the bound \eqref{random}}&&\text{for }p\ge\tfrac{N-2}2 .
\end{aligned}
\end{equation}

Proposition~\ref{dual} and \eqref{random} do not hold for the two explicit measurements. For example, the scalar weights $\frac35,\frac25$ give $\Epg=\frac{12}{25}$ and $\Esq=\frac6{13}$, whereas the two upper bounds are $\frac{99-\sqrt{201}}{200}$ and $\frac25$. For them there is the following bound, which extends a theorem of Weiner.

\begin{proposition}\label{quadratic}
Let $\sum_i\Tr A_i=1$ and $\theta=1-\frac{2p}{N-1}$. Each of the numbers $\Eopt$, $\Esq$, $1-(\Tr T)^2$ and $\Epg$ is at most
\[
 1-\frac1N-\frac{2(N-1)}{N^2}\,\theta^2 .
\]
For $N\ge3$ and $p\ge\frac12\bigl(N-1-\sqrt{N(N-1)/2}\bigr)$ this is the largest value of $1-(\Tr T)^2$ and of $\Epg$ for the given $p$.
\end{proposition}

For three equally likely states and for the first three numbers the inequality is \cite[Theorem~6.2]{weiner} with its proof, where the right side is $\frac23-\frac49(1-p)^2$. Weiner's proof works in general, and a similar short argument gives the bound for the pretty good measurement. In the notation of \eqref{threebounds} the inequality for $\Eopt$ is $(N-1)\,\theta^2\le\frac{Nt}2$. It lies between the first two, and all three agree for $t=1$, that is, for $\Eopt=1-\frac2N$.

\begin{corollary}\label{large}
Let $\sum_i\Tr A_i=1$. If $\Epg\ge1/N$, then $\Epg\le C_N\,p$. In particular, this holds for $N$ equally likely states in dimension at most $N-1$.
\end{corollary}

For $N$ equally likely states in dimension $d<N$ we have $\Eopt\ge1-\frac dN$, and Theorem~\ref{measurements} in the form \eqref{threebounds} gives $(N-1)\,\theta^2\le N\bigl(1-\frac1d\bigr)$. This inequality is due to Brunner, Navascu\'es and V\'ertesi, who used it to test the dimension of a system \cite[(17)]{bnv}. For $d=N-1$ it says $p\ge p_N$, with equality for the regular simplex \cite[(18)]{bnv}.

The argument for Corollary~\ref{large} also gives $\Eopt\le C_N\,p$ when $\Eopt\ge1/N$. This is the easy part of Theorem~\ref{main}. For small $p$ the function $u/(1+u)$ is close to $4p$, and Theorem~\ref{measurements} hardly improves the bound \eqref{four}. For small errors the pretty good measurement does not have the constant $C_N$.

\begin{proposition}\label{pgmfails}
Let $N\ge3$ and $m=N-1$. The supremum of $\Epg/p$ over all families of $N$ weighted states with $p>0$ is at least
\[
 L_N=\frac{(m-1)\sqrt{m^2+6m+1}-m^2+6m-1}{2m}>4-\frac4N>C_N .
\]
The first values are $L_3=\frac{7+\sqrt{17}}4=2.780\ldots$ and $L_4=\frac{4+2\sqrt7}3=3.097\ldots$
\end{proposition}

The next theorem describes the cases of equality in Theorem~\ref{measurements}. By a projection we always mean an orthogonal projection.

\begin{theorem}\label{equality}
Let $\sum_i\Tr A_i=1$ and $p>0$. The following statements are equivalent.
\begin{enumerate}
\item[(a)] $1-(\Tr T)^2=u/(1+u)$.
\item[(b)] $\Eopt=u/(1+u)$.
\item[(c)] $\Esq=u/(1+u)$.
\item[(d)] $\Epg=u/(1+u)$.
\item[(e)] There are a number $\mu>1$ and projections $P_1,\dots,P_N$ on the support of $S$ that commute with $S$, such that $A_i=SP_i/\mu$, $\ \sum_iP_i=\mu$ and
\[
 P_iP_jP_i=\frac{\mu-1}{N-1}\,P_i\qquad(i\ne j).
\]
\end{enumerate}
In this case $u=\mu-1$, $\Eopt=1-\frac1\mu$, all states have the probability $\Tr A_i=\frac1N$, and either $\mu=N$ or $\frac N{N-1}\le\mu\le\frac N2$.
\end{theorem}

Condition (e) means that on every eigenspace of $S$ belonging to a positive eigenvalue the ranges of $P_1,\dots,P_N$ form an \emph{equi-isoclinic tight fusion frame} with the same constant $\mu$. Equi-isoclinic subspaces were introduced by Lemmens and Seidel \cite{ls}, see \cite{fgi} for the relation to frames. For subspaces of dimension one these are the equiangular tight frames.

\begin{theorem}\label{supremum}
For every $p>0$ the supremum of $\Eopt$ over all finite families of weighted states with pair sum $p$ and total trace one, with $N$ and $d$ arbitrary, is $4p/(1+4p)$. It is not attained. The numbers $\Esq$, $\Epg$ and $1-(\Tr T)^2$ have the same supremum.
\end{theorem}

\paragraph{The quantity $1-\Tr T$.}
Tyson proved that $\Gamma^*=1-\Tr T$ is the minimum of $1-\sum_i\nm{Z_iA_i}_1$ over all matrices $Z_i$ with $\sum_iZ_i^*Z_i=1$ and that $\Gamma^*\le\Eopt\le\Esq\le\Gamma^*(2-\Gamma^*)$ \cite{tyson}. Audenaert and Mosonyi conjectured $\Gamma^*\le1-(1+4p)^{-1/2}\le2p$ \cite[Conjecture~3.8]{am}. In their notation $4p$ is $4(r-1)P^*_{e,2}$, where $r$ is the number of states. The first inequality follows from Theorem~\ref{measurements}, because $u\le4p$, and the second one is elementary. By Theorem~\ref{supremum} the number $1-(1+4p)^{-1/2}$ is the best bound for $\Gamma^*$ in terms of $p$ alone. The conjecture also follows from an inequality that Eriksson published shortly before this paper was written. We explain this now.

\paragraph{Earlier work.}
Several papers from September to December 2026 are close to ours. We found them by searching arXiv, Zenodo and GitHub.

\emph{The number $1-(\Tr T)^2$.} For positive semidefinite $A$ and $B$ with orthonormal eigenvectors $e_k$ and $f_l$ and eigenvalues $a_k$ and $b_l$ let
\begin{equation}\label{phi}
 \Phi(A,B)=\sum_{a_k+b_l>0}\frac{a_kb_l}{a_k+b_l}\,|\langle e_k,f_l\rangle|^2,\qquad \Phi=\sum_{i<j}\Phi(A_i,A_j).
\end{equation}
Eriksson \cite[Theorem~1.2]{eriksson2} proved an inequality which for total trace one says $(\Tr T)^{-2}\le1+4\Phi$. Lemma~\ref{weights} and the remark after it show $4\Phi\le u$. So the bound for $1-(\Tr T)^2$ in Theorem~\ref{measurements} is a consequence of Eriksson's inequality. The same theorem determines when equality holds in that inequality for matrices of finite rank. The matrices are then built from unit norm tight frames with a common redundancy. Equality in the bound by $u$, which we treat in Theorem~\ref{equality}, requires in addition that the subspaces are equi-isoclinic. Our proof is independent of it and short, and the same argument works for the pretty good measurement. Audenaert and Kittaneh conjectured $1-\Tr T\le2c\,p$ with some constant $c$ and believed that $c=1$ is possible \cite[Conjecture~8]{ak}. Since $1-\Tr T\le\Eopt$, the bounds of \cite{cl} and \cite{ll} give this with $c=4$ and with $c=2$. The inequality with $c=1$ was proved in two papers of 28 November 2026, by Briel \cite{briel} and by an author who signs as yinghuochong \cite{yinghuochong}, and again by Eriksson \cite{eriksson,eriksson2} in December.

\emph{Equally likely pure states.} Put $D_s=\sum_{i\ne j}\Tr A_i^{1-s}A_j^s$ for $0<s<1$. Audenaert and Mosonyi proved $\Tr T\ge(1+D_{1/2})^{-1/2}$ for all weighted states \cite[Proposition~3.4]{am}. For equally likely pure states $D_s$ does not depend on $s$, and $D_s\le u$ by the Cauchy--Schwarz inequality. So for these states the first part of Theorem~\ref{measurements} is contained in \cite{am} and \cite{tyson}, and the bound for $\Epg$ follows from an inequality of Montanaro \cite[(10)]{montanaro} and Jensen's inequality. Yates \cite{yates} proved $\Eopt\le D_s/(1+D_s)$ for all weighted states, with equality for the equally likely states of a unit norm tight frame, and our use of frames in Section~\ref{sec:equality} follows these examples. In general $D_s$ is not bounded by a constant multiple of $p$.

\emph{The constant $C_N$.} Xie \cite{xie} proved $\Epg\le C_N\,p$ for equally likely pure states, without a condition on the error. For mixed states Xie compares $\Epg$ with the sum $p_{\mathrm{pg}}\ge p$ of the errors of the pretty good measurements of the pairs. There $\Epg\le C_N\,p_{\mathrm{pg}}$ is proved when the average state is maximally mixed on its support, and for $N=3$ and arbitrary states when $\Epg\ge\frac13$. R\o dgaard \cite{roedgaard} proved $\Epg\le\bigl(1+\sqrt{1-1/N}\bigr)^2p_{\mathrm{pg}}$ for all weighted states. The same paper treats the sums over all subsets of $k$ states, normalized so that every pair is counted once, and shows that the best constants decrease strictly in $k$. This answers another question of Lee and Lami \cite[Remark~8]{ll}. Since $p_{\mathrm{pg}}\ge p$, these results do not give Theorem~\ref{main}.

\emph{Three states.} Weiner \cite{weiner} studies the least errors of all pairs and of the triple for three equally likely states. For the slice where the errors of the three pairs are equal, the paper shows the classical region and the region of general probabilistic theories and leaves the boundary of the quantum region open \cite[Figure~1]{weiner}. In our notation the points of this slice are $(p,3\Eopt)$. So Corollary~\ref{three} determines the quantum region there. Weiner proved the bound in Proposition~\ref{quadratic} for three equally likely states, which already gives $\Eopt\le C_3\,p$ when $\Eopt\ge\frac13$. Weiner also conjectured $\Eopt\le p+\frac{\sqrt3}2-\frac23$ and proved this for qubits and for pure states. Wang \cite{wang} proved it for all equally likely states and characterized the maximizers with a stability theorem. Chen \cite{chen} proved it for all priors, and Fan \cite{fan} gave another proof, whose algebraic part is verified in Lean. Chaturvedi, Paw\l owski and Saha \cite{cps} had studied three equally likely states before. Let $E_{\mathrm{ex}}=\min\sum_i\Tr A_iM_i$ be the least error in excluding one of the states. In our notation their semidefinite programs give $\Eopt+E_{\mathrm{ex}}\le C_3\,p$ whenever the left side is at most $\frac13$ \cite[arXiv version~2, (236)]{cps}. This is numerical evidence and not a proof. Wang \cite[Section~S7]{wang} proved $1-p\le\frac{3\sqrt3}4(1-\Eopt-E_{\mathrm{ex}})$ for three equally likely states and reduced the inequality of \cite{cps} to a statement about three matrices of equal trace with $E_{\mathrm{ex}}=0$, by subtracting an optimal matrix of the exclusion problem. That statement was left open. In our notation it is $\Eopt\le C_3\,p$. So Theorem~\ref{main} completes Wang's argument, and Remark~\ref{complements} extends it to every $N$.
Newton \cite{newton} proved for equal priors a stronger form of Weiner's inequality,
\begin{equation}\label{newton}
 \Eopt-p\le\Bigl(\tfrac{3\sqrt3}4-1\Bigr)(1-\Eopt)-c\,\bigl|\Eopt-\tfrac13\bigr|\qquad\text{with }c=\tfrac{3\sqrt3}{16}=0.32\ldots
\end{equation}
and determined the cases of equality in Weiner's bound. With $c=0$ this is contained in the inequality of Wang that we just mentioned, and for $\Eopt\ge\frac13$ also in \cite[Proposition~2]{chen}. By Corollary~\ref{three} the inequality \eqref{newton} holds with $c=\frac{9\sqrt3-12}4=0.89\ldots$, also for unequal priors, and this is the best constant. Wang, Chen, Fan and Newton all use exact sums of squares in self-adjoint unitaries. Our proof for three and four states does the same. Proposition~\ref{majorant} generalizes Newton's proof. Wang, Chen and Fan use the three unitaries of the best tests for the pairs. Newton also uses one unitary for each state, a dilation that is built with the optimal matrix of the dual problem. We take these unitaries and the linear term $\sum_iX_i$ from there. The proof for five or more states is different.

\emph{Tests in place of states.} For $N=3$ and projections $F_{ij}$ Wang \cite{wang}, Chen \cite{chen} and Fan \cite{fan} constructed measurements with $M_i\ge1-\sum_{j\ne i}F_{ij}-\bigl(\frac{\sqrt3}2-\frac23\bigr)$. Corollary~\ref{tournament} has a factor in place of the additive constant. Audenaert and Mosonyi restated one of their conjectures in a similar form \cite[Conjecture~5.8]{am}. Two related questions are treated by quantum union bounds \cite{ov}, which estimate the error of a sequence of tests, and by tests for a disjunction, where one test replaces several. Yates \cite{yates2} determined the best constant for one test in place of a disjunction of noncommuting projections, see there for the earlier literature.

What is new here, to our knowledge, is Theorem~\ref{main} for all $N\ge3$. Some cases were known: commuting matrices, equally likely pure states \cite{xie}, three states with $\Eopt\ge\frac13$, where it follows from \cite{weiner} for equal priors and from \cite{chen} for all priors, and errors $\Eopt\ge1-\frac{C_N}4$, where it follows from the bound $\Eopt\le4p/(1+4p)$. The results of \cite{tyson,eriksson2,ll} give that bound for every $N$ and all priors. Also new are, as consequences of Theorem~\ref{main}, the second upper bound and, for $p<\frac{N-2}2$, the largest values in Theorem~\ref{region}, Corollary~\ref{three} and Corollary~\ref{tournament}. Other new results are the bound $u/(1+u)$ for $\Epg$ for mixed states and arbitrary priors, Corollary~\ref{large} for general states, Proposition~\ref{pgmfails}, Theorem~\ref{equality} and the exact supremum in Theorem~\ref{supremum}. There the upper bound $4p/(1+4p)$ follows from the same earlier results, except for $\Epg$. For $\Eopt$ also Proposition~\ref{dual} seems to be new. Proposition~\ref{quadratic} is a modest extension of Weiner's theorem.

\paragraph{Organization.}
Section~\ref{sec:sharp} proves the inequality in Theorem~\ref{main} for five or more states, and Section~\ref{sec:threefour} for three and four states. Section~\ref{sec:region} contains the proofs of Theorem~\ref{region} and of Corollaries~\ref{three} and~\ref{tournament}. Section~\ref{sec:bound} proves Theorem~\ref{measurements}, Propositions~\ref{dual} and~\ref{quadratic} and Corollary~\ref{large}, and Section~\ref{sec:pgmsmall} proves Proposition~\ref{pgmfails}. Section~\ref{sec:equality} treats equality and the supremum, and it contains the regular simplex, which shows that $C_N$ is best possible. Section~\ref{sec:open} collects open questions. Section~\ref{sec:lean} says what is verified in Lean. The Lean files and the programs are archived at \cite{archive}. File names such as \texttt{checks/verify.py} refer to this archive. The proofs, the programs and the text were generated by an AI system, as described in Section~\ref{sec:origin}.

\sect{The sharp constant for five or more states}\label{sec:sharp}

In this section we prove the inequality in Theorem~\ref{main} for $N\ge5$. The proof is a construction. We write the least error and a lower bound for the pair sum as linear functions of the same $N$ positive matrices $D_1,\dots,D_N$ and find an operator $J$ for which the coefficients compare in the right way. The search for $J$ was numerical. The proof below uses only exact arithmetic with explicit polynomials. All letters that are introduced in this section are used in this sense only here. In particular, $\theta$ is a block diagonal operator in this section and not the number in Propositions~\ref{dual} and~\ref{quadratic}. From Section~\ref{sec:J} on, $a$ and $a_0$ are numbers and not the matrices $a$ and $a_i$ in Lemmas~\ref{blocks} and~\ref{pairbound}.

\subsection{A linear problem}

Let $A_1,\dots,A_N\ge0$ be matrices of size $d$. We write operators on $\C^d\otimes\C^N$ as block matrices $Y=(Y_{ij})$ with $N^2$ blocks of size $d$, and block diagonal ones as $D=\operatorname{diag}(D_1,\dots,D_N)$.

\begin{lemma}\label{blocks}
There are $a_i$ with $a_ia_i^*=A_i$, matrices $D_i\ge0$ and a block matrix $X\ge0$ with $X_{ii}=1$ for all $i$, such that
\[
 a_i^*a_j=(XDX)_{ij}\quad(1\le i,j\le N)\qquad\text{and}\qquad\Eopt=\Tr XDX-\Tr D .
\]
\end{lemma}
\begin{proof}
Let $(M_i)$ be an optimal measurement and $H$ an optimal matrix of the dual problem \cite{ykl}, so $H\ge A_i$ and $\Tr H=\sum_i\Tr A_iM_i$. Then $\sum_i\Tr(H-A_i)M_i=0$, and since no term is negative, $A_iM_i=HM_i$ for all $i$. Let $a_i=A_i^{1/2}$, let $R$ be the inverse square root of $H$ on its support and $P=RHR$ the projection onto the support. Since $0\le A_i\le H$, we have $Pa_i=a_i$. Put $c_i=Ra_i$. Then $c_ic_i^*=RA_iR\le P$, so $c_i^*c_i\le1$. We define
\[
 D_i=a_iM_ia_i,\qquad X_{ij}=c_i^*c_j\ \ (i\ne j),\qquad X_{ii}=1 .
\]
The matrix $X$ is the sum of $(c_i^*c_j)_{i,j}$ and the block diagonal matrix with the blocks $1-c_i^*c_i$. Hence $X\ge0$. For $i\ne l$ we get
\[
 X_{il}D_l=a_iR^2A_lM_la_l=a_iR^2HM_la_l=a_iPM_la_l=a_iM_la_l ,
\]
and for $i=l$ this holds by definition. In the same way $a_iM_la_lX_{lj}=a_iM_lA_lR^2a_j=a_iM_lHR^2a_j=a_iM_la_j$ for $l\ne j$, and again this is clear for $l=j$. We sum over $l$ and find $(XDX)_{ij}=a_ia_j$. Finally $\Eopt=\sum_i\Tr A_i-\sum_i\Tr A_iM_i=\sum_i\Tr(XDX)_{ii}-\sum_i\Tr D_i$.
\end{proof}

For $Q\ge0$ let $h(Q)=\frac12\bigl((1+4Q)^{1/2}-1\bigr)$. This is the positive solution of $h(Q)+h(Q)^2=Q$. It is unique, because $(h(Q)+\frac12)^2=Q+\frac14$.

\begin{lemma}\label{pairbound}
For all matrices $a,b,z$ of size $d$,
\[
 \err(aa^*,bb^*)\ge2\Rea\Tr z\,b^*a-\Tr a^*a\,h(zz^*)-\Tr b^*b\,h(z^*z).
\]
\end{lemma}
\begin{proof}
Let $h=h(zz^*)$ and $h'=h(z^*z)$. The matrix $h''=z^*(1+h)^{-1}z$ is positive semidefinite, and since $zz^*=h(1+h)$ we have
\[
 h''+h''^2=z^*(1+h)^{-1}z+z^*(1+h)^{-1}h(1+h)(1+h)^{-1}z=z^*z .
\]
So $h''=h'$. Therefore
\[
 \begin{pmatrix}1+h&-z\\-z^*&h'\end{pmatrix}=\begin{pmatrix}1+h\\-z^*\end{pmatrix}(1+h)^{-1}\begin{pmatrix}1+h&-z\end{pmatrix}\ge0,
 \qquad\begin{pmatrix}h&-z\\-z^*&1+h'\end{pmatrix}\ge0,
\]
where the second matrix is treated in the same way with $z^*$ in place of $z$. With the row $(a,b)$ we get
\[
 F_1=a(1+h)a^*+bh'b^*-azb^*-bz^*a^*\ge0,\qquad F_2=aha^*+b(1+h')b^*-azb^*-bz^*a^*\ge0 .
\]
For $0\le M\le1$ the inequality $\Tr F_1(1-M)+\Tr F_2M\ge0$ says that the error $\Tr aa^*(1-M)+\Tr bb^*M$ is at least the right side of the lemma.
\end{proof}

Let $C>0$ and let $J$ be a self-adjoint block matrix. We put
\[
 S_i=\sum_{j\ne i}h\bigl(C^{-2}J_{ij}J_{ji}\bigr),\qquad B_i=J_{ii}-1-CS_i,\qquad T_i=1-\bigl(X(J-B)X\bigr)_{ii}
\]
with $B=\operatorname{diag}(B_1,\dots,B_N)$.

\begin{proposition}\label{criterion}
If for the matrix $X$ of Lemma~\ref{blocks} there is a self-adjoint $J$ with $T_i\ge0$ for all $i$, then $\Eopt\le C\,p$.
\end{proposition}
\begin{proof}
We use Lemma~\ref{pairbound} for each pair $i<j$ with $a=a_i$, $b=a_j$ and $z=-C^{-1}J_{ij}$ and add the results. Since $a_j^*a_i=(XDX)_{ji}$, this gives
\begin{align*}
 C\,p&\ge-\sum_{i\ne j}\Tr J_{ij}(XDX)_{ji}-C\sum_i\Tr S_i(XDX)_{ii}\\
 &=-\Tr JXDX+\sum_i\Tr(J_{ii}-CS_i)(XDX)_{ii}=\Tr XDX-\Tr(J-B)XDX .
\end{align*}
The last trace is $\sum_i\Tr D_i\bigl(X(J-B)X\bigr)_{ii}=\Tr D-\sum_i\Tr D_iT_i$. So $C\,p\ge\Eopt+\sum_i\Tr D_iT_i\ge\Eopt$.
\end{proof}

From now on $X\ge0$ is any block matrix with $X_{ii}=1$. Its spectrum lies in $[0,N]$, because $\langle\xi,X\xi\rangle\le N\sum_i\langle\xi_i,X_{ii}\xi_i\rangle$ by the Cauchy--Schwarz inequality.

\subsection{Removing the square roots}

The operators $S_i$ contain square roots. The next lemma replaces them by squares. It contains a free operator $\zeta_i$ in each block. We write $\{Y,Z\}=YZ+ZY$, $n=N-1$ and
\[
 G_i=C(J_{ii}-1)+\tfrac1n\bigl(\{\zeta_i,J_{ii}-1\}-\zeta_i^2\bigr)-\sum_{j\ne i}J_{ij}J_{ji},\qquad\omega_i=1+\frac{\zeta_i}{nC} .
\]

\begin{lemma}\label{local}
Let $\zeta_i\ge0$ for all $i$. If $G_i\ge0$ and $C\,\omega_i\bigl(1-(XJX)_{ii}\bigr)\omega_i+G_i\ge0$ for all $i$, then $T_i\ge0$ for all $i$.
\end{lemma}
\begin{proof}
We use the following fact. If $L>0$, $Y=Y^*$ and $\{L,Y\}\ge0$, then $Y\ge0$. Indeed, for a unit eigenvector $\xi$ to the least eigenvalue $m$ of $Y$ we have $0\le\langle\xi,\{L,Y\}\xi\rangle=2m\langle\xi,L\xi\rangle$.

We omit the index $i$ and put $c=1/C$, $\eta=c\zeta/n$, $\omega=1+\eta$, $V=\sum_{j\ne i}J_{ij}J_{ji}$. The $n$ operators $R_j=h(c^2J_{ij}J_{ji})$ satisfy $R_j+R_j^2=c^2J_{ij}J_{ji}$, and $S=\sum_jR_j$. Since $S^2\le n\sum_jR_j^2$, we get $S+\frac1nS^2\le c^2V$. Moreover $\{c\zeta,S\}\le S^2+c^2\zeta^2$. Hence
\[
 \bigl\{\tfrac12+\eta,S\bigr\}=S+\tfrac1n\{c\zeta,S\}\le c^2V+\tfrac{c^2}n\zeta^2 .
\]
For $Y=c(J_{ii}-1)-S=cB_i$ it follows that $\{\frac12+\eta,Y\}\ge c^2G_i\ge0$. So $B_i\ge0$, for every $i$. In addition,
\[
 \omega\,Y\,\omega=\bigl\{\tfrac12+\eta,Y\bigr\}+\eta Y\eta\ge c^2G_i .
\]
With $A'=1-(XJX)_{ii}$ we obtain $\omega(A'+B_i)\omega\ge\omega A'\omega+cG_i\ge0$, so $A'+B_i\ge0$. Finally $T_i=A'+\sum_jX_{ij}B_jX_{ji}\ge A'+B_i\ge0$, because all $B_j$ are positive semidefinite and $X_{ii}=1$.
\end{proof}

\subsection{The operator \texorpdfstring{$J$}{J}}\label{sec:J}

Let $N\ge5$, $\nu=\frac1N$ and $s=\sqrt{1-2\nu}$. Then $\nu=\frac{1-s^2}2$ and $\sqrt{3/5}\le s<1$, and all constants are rational functions of $s$:
\[
 C=C_N=(1+s)^2,\quad a=\frac{(1+s)^2}{4s},\quad a_0=a-1=\frac{(1-s)^2}{4s},\quad\gamma=a-1+\nu,\quad\kappa=\frac{\nu^2(1-\nu)}{s^2} .
\]
We need the identities
\begin{equation}\label{constants}
\begin{gathered}
 \nu^2=4s^2aa_0,\qquad\kappa=4(1-\nu)aa_0,\\
 \gamma-a\nu=(1-\nu)a_0,\qquad2a\nu-\gamma=\tfrac14(1-s)(2+s+s^2)>0 .
\end{gathered}
\end{equation}
Let
\[
\begin{aligned}
 k(x)&=(1-x)^2,&f(x)&=1+(2a-\nu)(1-x)&&\text{for }0\le x\le1,\\
 k(x)&=0,&f(x)&=\tfrac1x-\bigl(1-\tfrac1x\bigr)\bigl(1-\nu-\tfrac1x\bigr)^2&&\text{for }x\ge1.
\end{aligned}
\]
We write $k=k(X)$ for the operator as well, and $\delta_i=k(X)_{ii}\ge0$. Then
\[
 \theta_i=(\delta_i-\nu)(\delta_i+\nu)^{-1},\qquad\theta=\operatorname{diag}(\theta_1,\dots,\theta_N),\qquad\zeta_i=\frac{\nu(1-\nu)}s(1+\theta_i)
\]
satisfy $-1\le\theta_i<1$, $\zeta_i\ge0$ and $\delta_i(1-\theta_i)=\nu(1+\theta_i)$. We take
\begin{equation}\label{J}
 J=f(X)-2\gamma\,(k\theta+\theta k).
\end{equation}
For this choice $\zeta_i/(nC)=a_0(1+\theta_i)$, so $\omega_i=a+a_0\theta_i$.

The choice can be explained by the two cases in which nothing may be lost. For the regular simplex, on the supports of the $A_i$, $X$ has the eigenvalues $0$ and $x_0=\frac1{1-\nu}$, all $\delta_i$ are equal to $\nu$, and $\theta=0$. On the orthogonal complements of the supports $X$ is the identity. For $X=1$ we have $\delta_i=0$ and $\theta_i=-1$. The function $f$ is chosen with the values $\frac1x$ at $x=1$ and $x=x_0$. Then $XJX=X$ in both cases.

\begin{lemma}\label{pinching}
Fix $i$ and $v\in\C^d$, regarded as a vector in the $i$-th block of $\C^d\otimes\C^N$. Let $w=\theta_iv$ in the same block, and
\[
 y=\theta kv,\qquad v'=\omega_iv=av+a_0w,\qquad W=(1-\nu)Xv'+akv,\qquad z=\theta W .
\]
Then
\begin{align}
 \nm{kv-y-\nu(v+w)}^2&\le(1-\nu)\langle v,kv\rangle,\label{pinchA}\\
 \nm{z-(1-\nu)w}^2&\le\nm{W-av-\gamma w}^2+\kappa\langle w,kw\rangle.\label{pinchB}
\end{align}
\end{lemma}
\begin{proof}
Let $g_j$ be the $j$-th block of $kv$. The $j$-th block of $kv-y$ is $(1-\theta_j)g_j$. For $j=i$ it is $(1-\theta_i)\delta_iv=\nu(1+\theta_i)v=\nu(v+w)$. So the left side of \eqref{pinchA} is $\sum_{j\ne i}\nm{(1-\theta_j)g_j}^2$. We have $g_j=K_j^*k^{1/2}v$, where $K_j$ is the $j$-th block column of $k^{1/2}$, and $K_j^*K_j=\delta_j$. The square of the norm of $(1-\theta_j)K_j^*$ is the norm of $(1-\theta_j)\delta_j(1-\theta_j)$. This is the maximum of $\frac{4\nu^2r}{(r+\nu)^2}\le\nu$ over the eigenvalues $r$ of $\delta_j$. So the sum is at most $n\nu\nm{k^{1/2}v}^2=(1-\nu)\langle v,kv\rangle$.

For \eqref{pinchB} we compare the blocks. For $j\ne i$ the blocks are $\theta_jW_j$ and $W_j$, and $\nm{\theta_j}\le1$. The $i$-th blocks are functions of $\delta_i$ applied to $v$, because $W_i=((1-\nu)\omega_i+a\delta_i)v$. For an eigenvalue $r$ of $\delta_i$ let $t=\frac{r-\nu}{r+\nu}$. By \eqref{constants} and $r-\nu(1+t)=rt$ the two sides without the last term are the squares of
\[
 t\bigl((1-\nu)(a+a_0t)+ar\bigr)-(1-\nu)t=t\bigl(art+\gamma(1+t)\bigr)\quad\text{and}\quad(1-\nu)(a+a_0t)+ar-a-\gamma t=art .
\]
So it remains to show $a^2r^2+\kappa r\ge\bigl(art+\gamma(1+t)\bigr)^2$. Since $1+t=\frac{2r}{r+\nu}$, the difference of the two sides is
\[
 r\Bigl(\kappa-\frac{4r(\gamma-a\nu)(ar+\gamma)}{(r+\nu)^2}\Bigr)=\frac{4(1-\nu)a_0\,r}{(r+\nu)^2}\Bigl((2a\nu-\gamma)r+a\nu^2\Bigr)\ge0 .\qedhere
\]
\end{proof}

The number $N$ enters the proof only through \eqref{pinchA}, the factor $\frac1n$ in $G_i$ and the bound $X\le N$. We also use the relations
\begin{equation}\label{relations}
\begin{gathered}
 \langle v,kw\rangle=\langle v,y\rangle,\qquad\langle w,kw\rangle=\langle w,y\rangle,\qquad\langle v,kv\rangle-\langle w,kw\rangle=\nu\nm{v+w}^2,\\
 \langle\xi,X\eta\rangle=\langle\xi,\eta\rangle\quad\text{for }\xi,\eta\in\{v,w\}.
\end{gathered}
\end{equation}
The first two hold because $\theta_i$ and $\delta_i$ commute, the third one follows from $\delta_i(1-\theta_i)=\nu(1+\theta_i)$, and the last one from $X_{ii}=1$.

\subsection{Two quadratic forms}

We have to show the two inequalities in Lemma~\ref{local}. Let $v,w,y,z$ be as in Lemma~\ref{pinching}. We express $\langle v,G_iv\rangle$ and $\langle v',(1-(XJX)_{ii})v'\rangle$ by inner products of these vectors with functions of $X$ in between. If $\Pi_x$ are the spectral projections of $X$ and $Q(x)$ is a real symmetric matrix that is positive semidefinite for every eigenvalue $x$ of $X$, then
\[
 \sum_x\sum_{\alpha,\beta}Q_{\alpha\beta}(x)\langle\Pi_xq_\alpha,\Pi_xq_\beta\rangle\ge0
\]
for all vectors $q_\alpha$. We write this sum as $\langle Q\rangle$ and describe $Q(x)$ by the quadratic form $Q(x)[v,w,y,z]$ in four real variables with the same names. So $v^2$ stands for $\nm v^2$, $x\,vw$ for $\Rea\langle v,Xw\rangle$, and so on. In the formulas $f$ and $k$ are $f(x)$ and $k(x)$. For a real number $l$ let $Q_G^l(x)$ be the quadratic form with the coefficients
\begin{equation}\label{QG}
\begin{aligned}
 v^2&:\ 4a(1-\nu)^2x+4a\gamma(1-k)^2-(1+2a-\nu-f)^2,\\
 2vw&:\ \tfrac\nu s(f-1)+2\gamma fk-\kappa+4a\gamma(\nu-k)-\gamma\bigl(C+2+\tfrac{2\nu}s\bigr)k-\nu(1-\nu)(1+s)(x-1),\\
 w^2&:\ -4\gamma^2k^2-\bigl(\tfrac{4\gamma\nu}s+4a\gamma(1-2s-\nu)\bigr)k+4a\gamma\nu-\kappa-l(x-1),\\
 2vy&:\ 2\gamma\bigl(f-(1-\nu)-2ak\bigr),\qquad2wy:\ 2\gamma(\nu-2\gamma k),\qquad y^2:\ 4\gamma(1-\nu),
\end{aligned}
\end{equation}
and let, with $v'=av+a_0w$ and $W=(1-\nu)xv'+akv$,
\begin{equation}\label{QT}
\begin{aligned}
 Q_T(x)={}&Q_G^{2\nu^3/s}(x)+C\Bigl(x(1-xf)\,v'^2+\frac{4\gamma}{1-\nu}\,xk\,v'(z-ay)\Bigr)\\
 &-\nu\Bigl((W-av-\gamma w)^2-(z-(1-\nu)w)^2+\kappa kw^2\Bigr).
\end{aligned}
\end{equation}

\begin{proposition}\label{forms}
For every real $l$ we have $\langle v,G_iv\rangle\ge\langle Q_G^l\rangle$, and
\[
 \bigl\langle v,\bigl(C\,\omega_i(1-(XJX)_{ii})\omega_i+G_i\bigr)v\bigr\rangle\ge\langle Q_T\rangle .
\]
\end{proposition}
\begin{proof}
Since $J$ is self-adjoint, $\sum_{j\ne i}\nm{J_{ji}v}^2=\nm{Jv}^2-\nm{J_{ii}v}^2$, where $Jv=f(X)v-2\gamma(kw+y)$. Let $m=(J_{ii}-1)v$. We use $\nm{J_{ii}v}^2=\nm v^2+2\Rea\langle v,m\rangle+\nm m^2$ and $\nm m^2\ge2\Rea\langle\zeta_iv,m\rangle-\nm{\zeta_iv}^2$ with $\zeta_iv=\frac{\nu(1-\nu)}s(v+w)$. Because of $1+\frac1n=\frac1{1-\nu}$ this gives
\[
 \langle v,G_iv\rangle\ge\nm v^2+\Rea\bigl\langle(C+2)v+\tfrac{2\nu}s(v+w),Jv-v\bigr\rangle-\kappa\nm{v+w}^2-\nm{Jv}^2 .
\]
The right side is $\langle Q^0\rangle$ for a form $Q^0(x)$, and comparing coefficients we find
\begin{align*}
 Q^0-Q_G^l={}&4a\gamma\bigl((1-\nu)kv^2-(kv-y-\nu(v+w))^2\bigr)+4a\gamma(1-\nu)\bigl(kv^2-kw^2-\nu(v+w)^2\bigr)\\
 &+8a\gamma(1-\nu)(kvw-vy)+8a\gamma(1-s-\nu)(kw^2-wy)\\
 &+(x-1)\bigl(-4a(1-\nu)^2v^2+2\nu(1-\nu)(1+s)vw+lw^2\bigr).
\end{align*}
By \eqref{pinchA} the first term has a nonnegative value, and by \eqref{relations} the values of all others are zero. This proves the first inequality. For the second one we note that $\theta Xv'=\frac1{1-\nu}(z-ay)$ and $\nm{v'}^2=\langle v',Xv'\rangle$. So
\[
 \langle v',(1-(XJX)_{ii})v'\rangle=\nm{v'}^2-\langle Xv',f(X)Xv'\rangle+4\gamma\Rea\langle kXv',\theta Xv'\rangle
\]
is the value of the bracket after $C$ in \eqref{QT}. We add $C$ times this to the first inequality with $l=2\nu^3/s$ and subtract $\nu$ times \eqref{pinchB}.
\end{proof}

It remains to prove a statement about real numbers.

\begin{proposition}\label{positive}
For $\sqrt{3/5}\le s<1$ and $0\le x\le\frac1\nu$ the forms $Q_G^l(x)$ with $l=-5\nu^2s$ and $Q_T(x)$ are positive semidefinite.
\end{proposition}
\begin{proof}
The coefficient of $y^2$ in both forms is $4\gamma(1-\nu)>0$. In $Q_T$ the coefficient of $z^2$ is $\nu$ and the product $yz$ does not occur. Let $\Delta_G'$ be the determinant of the part of $Q_G^l$ in the variables $y,v$, and $\Delta_G$ its full determinant. Let $\Delta_T'$ be the determinant of the part of $Q_T$ in the variables $y,z,v$, and $\Delta_T$ its full determinant. For $x\ge1$ we use $o=1/x\in[\nu,1]$. Then the four determinants are products of explicit factors and polynomials with integer coefficients,
\begin{equation}\label{dets}
\begin{array}{@{}lll@{}}
 &0\le x\le1&1\le x\le\frac1\nu\\[3pt]
 \Delta_G'&\dfrac{x(1-s)(1+s)^2q}{16s^4}\,P_1(s,x)&\dfrac{(1-s)(1+s)^2qe^2}{64os^2}\,P_2(s,o)\\[9pt]
 \Delta_G&\dfrac{x(1-x)(1-s)^2(1+s)^4q}{128s^6}\,P_3(s,x)&\dfrac{(1-o)(1-s)^3(1+s)^4qe^2}{256o^2s^3}\,P_4(s,o)\\[9pt]
 \Delta_T'&\dfrac{x(1-s)^2(1+s)^3q}{512s^6(1+s^2)^2}\,P_5(s,x)&\dfrac{(1-s)^2(1+s)^3qe^2}{512o^2s^3}\,P_6(s,o)\\[9pt]
 \Delta_T&\dfrac{x(1-x)^2(1-s)^3(1+s)^4q}{16384s^8(1+s^2)^2}\,P_7(s,x)&\dfrac{(1-o)^2(1-s)^4(1+s)^4qe^2}{16384o^3s^4}\,P_8(s,o)
\end{array}
\end{equation}
with $q=1+s+2s^2$ and $e=1+s^2-2o$. The polynomials $P_1,\dots,P_8$ are determined by these equations. They have between $14$ and $160$ terms, and their coefficients are listed in the file \texttt{checks/forms.json}. The factors that vanish at $x=0$, at $x=1$ and at $x=x_0$, where $e=0$, belong to the two cases of equality.

All eight polynomials are positive for $\frac{10}{13}<s<1$ and $0\le x\le1$ or $\nu\le o\le1$. To see this we put $s=\frac{10}{13}+\frac3{13}t$, and $x=1-r$ or $o=\nu+(1-\nu)r$, with $0<t<1$ and $0\le r\le1$, and expand the polynomial in the products
\[
 t^\alpha(1-t)^{m-\alpha}\,r^\beta(1-r)^{n'-\beta}\qquad(0\le\alpha\le m,\ 0\le\beta\le n').
\]
With the following degrees all coefficients are nonnegative, and for each $\beta$ one of them is positive.
\begin{center}\small
\begin{tabular}{@{}lcccccccc@{}}
\toprule
&$P_1$&$P_2$&$P_3$&$P_4$&$P_5$&$P_6$&$P_7$&$P_8$\\
\midrule
$(m,n')$&$(8,3)$&$(10,5)$&$(12,4)$&$(12,5)$&$(17,5)$&$(13,6)$&$(23,7)$&$(15,6)$\\
number of coefficients&$36$&$66$&$65$&$78$&$108$&$98$&$192$&$112$\\
\bottomrule
\end{tabular}
\end{center}

Since $(\frac{10}{13})^2<\frac35$, it follows for $x\notin\{0,1,x_0\}$ that the leading principal minors of both forms, in the order $y,z,v,w$, are positive. So the forms are positive definite. For the three remaining values of $x$ the claim follows by continuity, because $f$ and $k$ are continuous.
\end{proof}

\begin{proof}[Proof of the inequality in Theorem~\ref{main} for $N\ge5$]
By Propositions~\ref{forms} and~\ref{positive} the operator $J$ in \eqref{J} satisfies the assumptions of Lemma~\ref{local}, for every block matrix $X\ge0$ with $X_{ii}=1$. So $T_i\ge0$ for all $i$, and Proposition~\ref{criterion} gives $\Eopt\le C_N\,p$.
\end{proof}

The program \texttt{checks/verify\_sharp.py} checks in exact arithmetic the identities \eqref{constants}, the scalar identities in the proof of Lemma~\ref{pinching}, the formula for $Q^0-Q_G^l$, the eight factorizations \eqref{dets} and the signs of the coefficients. The proof is also verified in Lean, see Section~\ref{sec:lean}. For $N=4$ and $N=3$ the program finds $P_7(s,1)<0$, so $\Delta_T<0$ for $x<1$ close to $1$, and $Q_T(x)$ is not positive semidefinite there. So the conclusion of Proposition~\ref{positive} does not extend to these two values of $s$, and this proof covers neither four states nor three. In numerical tests (\texttt{checks/sharp\_numerics.py}) the operators $T_i$ for this $J$ were positive semidefinite for $N=3$ and $N=4$ as well, but we have no proof.

\sect{Three and four states}\label{sec:threefour}

For three and four states the inequality in Theorem~\ref{main} follows from operator inequalities for self-adjoint unitaries. The next proposition holds for every $N$.

\begin{proposition}\label{majorant}
Let $C>0$ and
\begin{equation}\label{Kg}
 g=N-1-\frac2C,\qquad K=N(N-1)-\frac{2(N-2)}C .
\end{equation}
Suppose that for all self-adjoint unitary operators $X_1,\dots,X_N$ on a finite-dimensional Hilbert space there are self-adjoint operators $U_{ij}$ $(i<j)$ with
\begin{equation}\label{major}
 U_{ij}\ge X_i-X_j,\qquad U_{ij}\ge X_j-X_i,\qquad\sum_{i<j}U_{ij}=K+g\sum_iX_i .
\end{equation}
Then $\Eopt\le C\,p$ for all positive semidefinite $A_1,\dots,A_N$.
\end{proposition}
\begin{proof}
Let $\tau=\sum_i\Tr A_i$. As in the proof of Lemma~\ref{blocks} there is a matrix $H$ with $H\ge A_i$ for all $i$ and $\Tr H=\tau-\Eopt$. We restrict to the support of $H$, which contains the supports of all $A_i$. The matrices $E_i=H^{-1/2}A_iH^{-1/2}$ satisfy $0\le E_i\le1$, so $Y_i=2E_i-1$ is a self-adjoint contraction. As in \cite{newton} we pass to the matrix
\[
 X_i=\begin{pmatrix}Y_i&(1-Y_i^2)^{1/2}\\(1-Y_i^2)^{1/2}&-Y_i\end{pmatrix},
\]
which is self-adjoint and unitary. Take $U_{ij}$ from the hypothesis and let $W_{ij}=H^{1/2}(U_{ij})_{11}H^{1/2}$, where the index $11$ denotes the upper left block. Since $H^{1/2}Y_iH^{1/2}=2A_i-H$, the inequalities in \eqref{major} give $W_{ij}\ge\pm2(A_i-A_j)$. For a projection $M$ we get $\Tr W_{ij}=\Tr W_{ij}M+\Tr W_{ij}(1-M)\ge2\Tr(A_i-A_j)(2M-1)$, and the maximum over $M$ is $2\nm{A_i-A_j}_1$. We sum over the pairs and use the identity in \eqref{major},
\[
 2\sum_{i<j}\nm{A_i-A_j}_1\le K\Tr H+g\sum_i(2\Tr A_i-\Tr H)=(K-gN)(\tau-\Eopt)+2g\tau .
\]
The left side is $2(N-1)\tau-4p$. By \eqref{Kg} we have $K-gN=\frac4C$, so the right side is $2(N-1)\tau-\frac4C\,\Eopt$. This gives $\Eopt\le C\,p$.
\end{proof}

For the constants in Theorem~\ref{main} these numbers are
\[
 N=3\colon\quad K=3\sqrt3,\quad g=3\sqrt3-4;\qquad\qquad N=4\colon\quad K=16\sqrt2-12,\quad g=8\sqrt2-9 .
\]

\begin{proposition}\label{certificate}
For $N=3$ and $N=4$ and $C=C_N$ operators $U_{ij}$ as in \eqref{major} exist. They can be chosen as polynomials in $X_1,\dots,X_N$ with coefficients in $\Q(\sqrt3)$ and $\Q(\sqrt2)$, respectively.
\end{proposition}
\begin{proof}
The proof is an exact certificate that was found by a computer. In the algebra generated by $X_1,\dots,X_N$ with the relations $X_i^2=1$ and $X_i^*=X_i$, words multiply by concatenation, and equal neighbors cancel. The certificate consists of polynomials $q_1,\dots,q_m$ in words of length at most three and of a positive definite matrix $(R_{kl})$, which for $N=4$ has two diagonal blocks. It defines
\begin{equation}\label{sos}
 U_{12}=X_2-X_1+\sum_{k,l}R_{kl}\,q_k^*q_l .
\end{equation}
So $U_{12}\ge X_2-X_1$ in every representation. The polynomial $U_{12}$ does not change when $X_1$ and $X_2$ are exchanged. This gives $U_{12}\ge X_1-X_2$. It does not change either under permutations of the other $X_i$. So $U_{ij}$ can be defined by relabelling, and the identity $\sum_{i<j}U_{ij}=K+g\sum_iX_i$ is an identity between finitely many coefficients. The matrix $R$ has size $9$ for $N=3$, and blocks of the sizes $18$ and $13$ for $N=4$. The polynomial $U_{12}$ has $62$ terms for $N=3$ and $833$ terms for $N=4$. The data are in the files \texttt{checks/certificate3.json} and \texttt{checks/certificate4.json}. The program \texttt{checks/verify.py} checks all these properties in exact arithmetic within a few seconds. Lean checks independently that $R$ is positive semidefinite, that \eqref{sos} holds, that $U_{12}$ does not change when $X_1$ and $X_2$ are exchanged, and that the relabelled polynomials have the sum $K+g\sum_iX_i$. This is all that Proposition~\ref{majorant} needs.
\end{proof}

Propositions~\ref{majorant} and~\ref{certificate} give the inequality $\Eopt\le C_N\,p$ for $N=3$ and $N=4$.

\begin{remark}\label{converse}
Conversely, if $\Eopt\le C\,p$ holds for all families of $N$ matrices, then operators $U_{ij}$ as in \eqref{major} exist for all $X_1,\dots,X_N$. So by Theorem~\ref{main} they exist for every $N$ with $C=C_N$. To see this let $Z=K+g\sum_iX_i$. The set of all sums $\sum_{i<j}U_{ij}$ with $U_{ij}\ge\pm(X_i-X_j)$ is convex, and it is closed because all $U_{ij}$ are positive semidefinite. With every element it contains all larger ones. So if $Z$ is not in this set, there is a matrix $\Lambda\ge0$ that separates $Z$ strictly from it. We may add a small multiple of the identity to $\Lambda$, because all elements of the set are positive semidefinite. Therefore we may assume that $\Lambda$ is positive definite, and
\[
 \Tr\Lambda Z<\sum_{i<j}\min_{U_{ij}}\Tr\Lambda U_{ij}=\sum_{i<j}\nm{\Lambda^{1/2}(X_i-X_j)\Lambda^{1/2}}_1 .
\]
For $A_i=\frac12\Lambda^{1/2}(1+X_i)\Lambda^{1/2}\le\Lambda$ and $\tau=\sum_i\Tr A_i$ the computation in the proof of Proposition~\ref{majorant} turns this into $\tau-\Tr\Lambda>C\,p$. But $\tau-\Tr\Lambda\le\Eopt$, a contradiction. We do not know whether for $N\ge5$ the $U_{ij}$ can be chosen as polynomials in $X_1,\dots,X_N$ with fixed coefficients.
\end{remark}

\sect{The possible pairs}\label{sec:region}

\begin{proof}[Proof of Theorem~\ref{region}]
Let $n=N-1$, $r=r_N$ and $C=C_N=(1+r)^2$. The lower bound is \eqref{lower}, the first upper bound is Theorem~\ref{main}, and the last one is the bound \eqref{random} of Loubenets. For the second one put $s=1-\Eopt$ and let $H$ be a matrix with $H\ge A_i$ for all $i$ and $\Tr H=s$, as in the proof of Lemma~\ref{blocks}. The complements $B_i=H-A_i$ are positive semidefinite and have the total trace $Ns-1$. They have the same differences as the $A_i$, up to the sign, and $\sum_{i<j}\nm{A_i-A_j}_1=n-2p$. So their pair sum is
\[
 \tfrac12\bigl(n(Ns-1)-(n-2p)\bigr)=p-n+\tfrac{nN}2s .
\]
Since $B_i\le H$, their least error is at least $(Ns-1)-s=ns-1$. Theorem~\ref{main} for the complements gives
\[
 ns-1\le C\bigl(p-n+\tfrac{nN}2s\bigr),\qquad\text{that is,}\qquad n\bigl(\tfrac{NC}2-1\bigr)s\ge C(n-p)-1 .
\]
From $\frac2N=1-r^2$ we get $\frac{NC}2-1=\frac{1+r}{1-r}-1=\frac{2r}{1-r}>0$, and this is the second upper bound.

If $A_1,\dots,A_N$ and $A_1',\dots,A_N'$ are two families with total trace one and $0\le\lambda\le1$, then $p$ and $\Eopt$ of the family $\lambda A_i\oplus(1-\lambda)A_i'$ are the corresponding convex combinations. So the set of all pairs $(p,\Eopt)$ is convex, compare \cite[Proposition~2.2]{weiner}. It contains the following five points.
\begin{center}\small\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}lll@{}}
\toprule
$p$&$\Eopt$&Example\\
\midrule
$0$&$0$&the numbers $1,0,\dots,0$\\
$p_N$&$\frac1N$&the regular simplex, see Section~\ref{sec:equality}\\
$p_N'$&$1-\frac{N-1}{N(N-2)}$&the complements $\frac1{N(N-2)}(1-P_i)$ in Proposition~\ref{dual}\\
$\frac{N-2}2$&$1-\frac1{N-1}$&the numbers $\frac1{N-1},\dots,\frac1{N-1},0$\\
$\frac{N-1}2$&$1-\frac1N$&the numbers $\frac1N,\dots,\frac1N$\\
\bottomrule
\end{tabular}
\end{center}
At the first two points the first upper bound in \eqref{regionbounds} is an equality, at the third and the fourth point the second one, and at the last two points the third one. The three bounds are affine functions of $p$. So each of them is also attained on the segment between its two points, that is, for $0\le p\le p_N$, for $p_N'\le p\le\frac{N-2}2$ and for $\frac{N-2}2\le p\le\frac{N-1}2$. This proves the last statement.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{three}]
For $N=3$ the five points in the proof above are the four points in the corollary, because the second and the third coincide. The set of all pairs contains their convex hull, and by \eqref{regionbounds} it is not larger. Now let $A_1,A_2,A_3$ be any family with total trace one. The direct sum of the six families $\frac16A_{\pi(1)},\frac16A_{\pi(2)},\frac16A_{\pi(3)}$, one for each permutation $\pi$, consists of three equally likely states with equal errors for the three pairs, and it has the same $p$ and the same $\Eopt$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{tournament}]
Let $L_i=\sum_{j\ne i}F_{ij}$. For $A_i\ge0$ the number $\sum_i\Tr A_iL_i$ is the sum of the errors $\Tr A_iF_{ij}+\Tr A_jF_{ji}$ of tests for the pairs. So it is at least $p$, and for given $A_i$ it is equal to $p$ for suitable projections $F_{ij}$. By Theorem~\ref{main} the minimum of $\sum_i\Tr A_i(1-M_i-C_NL_i)$ over all measurements is at most zero for all $A_i\ge0$ with total trace one. By the minimax theorem there is one measurement for which these numbers are at most zero for all $A_i$. This means $1-M_i-C_NL_i\le0$ for all $i$.

Conversely, suppose that the statement holds with a number $C$ in place of $C_N$. We multiply the inequalities by $A_i\ge0$, take traces and add them. This gives $\Eopt\le C\sum_i\Tr A_iL_i$ for all choices of the $F_{ij}$, so $\Eopt\le C\,p$. By Theorem~\ref{main} we have $C\ge C_N$.
\end{proof}

\begin{remark}\label{complements}
One can also subtract a common part of the states. By duality the least error $E_{\mathrm{ex}}=\min\sum_i\Tr A_iM_i$ in excluding a state is the largest trace of a Hermitian matrix $Z$ with $Z\le A_i$ for all $i$. The matrices $A_i-Z$ are positive semidefinite, and they have the same differences as the $A_i$. Their pair sum is $p-\frac{N(N-1)}2E_{\mathrm{ex}}$, and their least error is $\Eopt-(N-1)E_{\mathrm{ex}}$. So Theorem~\ref{main} gives the stronger inequality
\[
 \Eopt+\frac{2(N-1)\,r_N}{1-r_N}\,E_{\mathrm{ex}}\le C_N\,p .
\]
For $N=3$ the factor of $E_{\mathrm{ex}}$ is $2+2\sqrt3=5.46\ldots$ For three equally likely states Weiner subtracts a common positive part in this way \cite[Proposition~A.2]{weiner}, and the reduction with an optimal matrix of the exclusion problem is due to Wang \cite[Section~S7]{wang}.
\end{remark}

\sect{Explicit measurements and large errors}\label{sec:bound}

We write $\nm Z=(\Tr Z^*Z)^{1/2}$ for the Hilbert--Schmidt norm, $\langle Y,Z\rangle=\Tr Y^*Z$, and $n=N-1$. In the proof of Theorem~\ref{measurements} the pairs enter only through the following lemma.

\begin{lemma}\label{weights}
Let $\sum_i\Tr A_i=1$. There are matrices $Z_{ij}$ $(1\le i,j\le N)$ with
\[
 Z_{ij}+Z_{ji}^*=1\quad\text{for all }i,j,\qquad\sum_{i,j}\Tr Z_{ij}A_jZ_{ij}^*=\frac{1+u}4 .
\]
\end{lemma}
\begin{proof}
For $i<j$ let $M_{ij}$ be a projection that attains the minimum in \eqref{helstrom} for $A=A_i$ and $B=A_j$. Put $D_{ij}=2M_{ij}-1$ and $D_{ji}=-D_{ij}$. These are self-adjoint unitary matrices with $\Tr(A_i-A_j)D_{ij}=\nm{A_i-A_j}_1$. Let $\theta=1-\frac{2p}n$, which lies in $[0,1]$, and
\begin{equation}\label{Z}
 Z_{ii}=\tfrac12,\qquad Z_{ij}=\tfrac12(1+\theta D_{ij})\quad(i\ne j).
\end{equation}
The first property is clear. The terms with $i=j$ in the sum add up to $\frac14$. For $i\ne j$ we have $4Z_{ij}^*Z_{ij}=1+\theta^2+2\theta D_{ij}$. The terms $(i,j)$ and $(j,i)$ together give $\frac14\bigl((1+\theta^2)\Tr(A_i+A_j)-2\theta\nm{A_i-A_j}_1\bigr)$. Now $\sum_{i<j}\Tr(A_i+A_j)=n$ and $\sum_{i<j}\nm{A_i-A_j}_1=n-2p=n\theta$. So the sum over $i\ne j$ is $\frac14\bigl(n(1+\theta^2)-2n\theta^2\bigr)=\frac n4(1-\theta^2)=\frac u4$.
\end{proof}

\begin{remark}\label{harmonic}
For a given pair $i\ne j$ the choice \eqref{Z} is in general not the best one. If we minimize $\Tr Z_{ij}A_jZ_{ij}^*+\Tr Z_{ji}A_iZ_{ji}^*$ under the condition $Z_{ij}+Z_{ji}^*=1$ entry by entry in the eigenbases of $A_i$ and $A_j$, the minimum is the number $\Phi(A_i,A_j)$ from \eqref{phi}. So the lemma shows $4\Phi\le u$, and the proofs below give the stronger bound $4\Phi/(1+4\Phi)$ for $1-(\Tr T)^2$ and for $\Epg$. Lee and Lami use the same quantity in their proof of \eqref{four}. The inequality $\Phi(A,B)\le\err(A,B)$ is Proposition~3 in \cite{ll} and part of \cite[Proposition~B.1]{cl}. It goes back to Jak\v{s}i\'c, Ogata, Pillet and Seiringer \cite[Proposition~3.2]{jops}.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{measurements} for the square measurement]
All $A_i$ vanish on the kernel of $S$, so nothing changes if we replace $\C^d$ by the support of $S$. Since $\sum_iA_i^2$ and $S$ have the same kernel, $T$ is then invertible. Put $t=\Tr T$ and $q=\Tr ST^{-1}S$.

The first inequality holds by definition. For the second, we repeat Tyson's argument. We have $t=\Tr T^{-1}\sum_iA_i^2=\sum_i\Tr A_i^{1/2}\bigl(A_i^{1/2}T^{-1}A_i\bigr)$, and therefore $t^2\le\sum_i\Tr A_i\cdot\sum_i\nm{A_i^{1/2}T^{-1}A_i}^2=1-\Esq$.

For the third inequality we use the Cauchy--Schwarz inequality twice. First,
\begin{equation}\label{cs1}
 1=(\Tr S)^2=\bigl(\Tr T^{1/2}\,T^{-1/2}S\bigr)^2\le t\,q .
\end{equation}
Second, take $Z_{ij}$ from Lemma~\ref{weights} and insert $1=Z_{ij}+Z_{ji}^*$ into $q=\sum_{i,j}\Tr T^{-1}A_iA_j$. The two parts are complex conjugates of each other, as one sees by exchanging $i$ and $j$. Hence
\[
 q=2\Rea\sum_{i,j}\Tr T^{-1}A_iZ_{ij}A_j=2\Rea\sum_{i,j}\bigl\langle A_iT^{-1}A_j^{1/2},\,Z_{ij}A_j^{1/2}\bigr\rangle ,
\]
and
\begin{equation}\label{cs2}
 q^2\le4\sum_{i,j}\nm{A_iT^{-1}A_j^{1/2}}^2\cdot\sum_{i,j}\nm{Z_{ij}A_j^{1/2}}^2=1+u .
\end{equation}
Here the first sum is $\Tr ST^{-1}T^2T^{-1}=1$, and the second sum is $\frac{1+u}4$ by the lemma. So $t^{-2}\le q^2\le1+u$, which is $1-t^2\le u/(1+u)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{measurements} for the pretty good measurement]
We again restrict to the support of $S$. Let $K_i$ be the support of $A_i$ and let $X_i\colon K_i\to\C^d$ be the restriction of $A_i^{1/2}$, so that $A_i=X_iX_i^*$. If $A_i=0$, then $K_i=0$ and the corresponding blocks are empty. Put $\mathcal K=\bigoplus_iK_i$ and $V=(X_1,\dots,X_N)\colon\mathcal K\to\C^d$. Then $VV^*=S$, and $G=V^*V$ is the Gram matrix with the blocks $X_i^*X_j$. We use three operators on $\mathcal K$.
\begin{itemize}
\item $B=\bigoplus_iB_i$ with $B_i=(X_i^*X_i)^{1/2}$. It is positive definite, and $\nm B^2=\Tr S=1$.
\item $Q=G^{1/2}$. Since $(V^*S^{-1/2}V)^2=V^*V$, the blocks of $Q$ are $X_i^*S^{-1/2}X_j$. We have $\nm Q^2=\Tr G=1$.
\item $R=2\int_0^\infty e^{-sB}Qe^{-sB}\,ds$. It is positive semidefinite and solves $RB+BR=2Q$. Lee and Lami \cite{ll} use the same integral with $B^2$ in place of $B$ and $G-B^2$ in place of $Q$.
\end{itemize}
The success probability of the pretty good measurement is
\[
 1-\Epg=\sum_i\Tr A_iS^{-1/2}A_iS^{-1/2}=\sum_i\nm{Q_{ii}}^2 .
\]
Put $a=\Tr QB=\sum_i\Tr Q_{ii}B_i$. It is positive, because $a=\nm{Q^{1/2}B^{1/2}}^2$, $B$ is invertible and $Q\ne0$. By the Cauchy--Schwarz inequality and $\nm B=1$ we have
\begin{equation}\label{asquare}
 a^2\le\sum_i\nm{Q_{ii}}^2=1-\Epg .
\end{equation}
It is therefore enough to prove $a^{-2}\le1+u$. Let $r=\nm{BR}^2=\Tr B^2R^2$ and $x=\Tr RG=\Tr RQ^2$.

\emph{A lower bound for $x$.} We claim that
\begin{equation}\label{lyap}
 a\,x\ge\frac{1+r}2\ge\sqrt r .
\end{equation}
Let $J=R-\frac1a$. The traces $\Tr JQJB=\nm{Q^{1/2}JB^{1/2}}^2$ and $\Tr JRJB^2=\nm{R^{1/2}JB}^2$ are nonnegative. The trace of $(RB+BR)B=2QB$ gives $\Tr RB^2=a$. Expanding the two traces and using $\Tr Q(RB+BR)=2\nm Q^2=2$ we get
\[
 y:=\Tr RQRB\ge\frac2a-\frac1a=\frac1a,\qquad z:=\Tr R^3B^2\ge\frac{2r}a-\frac1a .
\]
From $2Q=RB+BR$ we obtain $2y=\Tr R(RB+BR)RB=2\Tr R^2BRB$ and
\[
 4x=2\Tr RQ(RB+BR)=2y+2\Tr R^2QB=2y+\Tr R^2(RB+BR)B=3y+z .
\]
Therefore $4x\ge\frac3a+\frac{2r-1}a=\frac{2+2r}a$, which is \eqref{lyap}.

\emph{An upper bound for $x$.} We insert $1=Z_{ij}+Z_{ji}^*$ into $x=\sum_{i,j}\Tr R_{ji}X_i^*X_j$. Again the two parts are complex conjugates of each other, so
\begin{equation}\label{cs3}
 x=2\Rea\sum_{i,j}\bigl\langle X_iR_{ij},\,Z_{ij}X_j\bigr\rangle\le2\Bigl(\sum_{i,j}\nm{X_iR_{ij}}^2\Bigr)^{1/2}\Bigl(\sum_{i,j}\nm{Z_{ij}X_j}^2\Bigr)^{1/2}=\sqrt{r(1+u)} .
\end{equation}
Here we used $\nm{X_iR_{ij}}=\nm{B_iR_{ij}}$ and $BR=(B_iR_{ij})_{ij}$ for the first sum and Lemma~\ref{weights} for the second. From \eqref{lyap} and \eqref{cs3} we get $\sqrt r/a\le\sqrt{r(1+u)}$. Since $r>0$, this gives $a^{-2}\le1+u$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{dual}]
Put $s=1-\Eopt$. As in the proof of Theorem~\ref{region} there is a matrix $H$ with $H\ge A_i$ for all $i$ and $\Tr H=s$. The complements $B_i=H-A_i$ are positive semidefinite, and $t=\sum_i\Tr B_i=Ns-1$. They have the same differences as the $A_i$, up to the sign, so
\[
 \sum_{i<j}\nm{B_i-B_j}_1=\sum_{i<j}\nm{A_i-A_j}_1=n-2p=n\theta .
\]
Since $H\ge B_i$, the least error for the family $(B_i)$ is at least $t-s$. If $t=0$, then all $B_i$ are zero, so $\theta=0$ and $s=\frac1N$, and the claim is true. Let $t>0$. For the family $(B_i/t)$, which has total trace one, the number $\theta$ is replaced by $\theta/t$. We have $u=n(1-\theta^2)$ and $1-\frac u{1+u}=(N-n\theta^2)^{-1}$. So Theorem~\ref{measurements} for this family gives
\[
 \frac st\ge\frac1{N-n\theta^2/t^2},\qquad\text{that is,}\qquad t\le Ns-\frac{ns\theta^2}{t^2}=1+t-\frac{ns\theta^2}{t^2} .
\]
Hence $\sqrt n\,\theta\sqrt s\le t=Ns-1$. So $\sqrt s$ is at least the positive root of $Nx^2-\sqrt n\,\theta x-1$. This is the claim.

Now let $A_i=\frac1{N(N-2)}(1-P_i)$. The vertices of the simplex have the inner products $-\frac1n$, and $\sum_iP_i=\frac Nn$. So the total trace is one, and the matrices $\frac n{N(N-2)}(1-P_i)$ form a measurement. It has the success probability $s=\frac n{N(N-2)}$. This is the largest possible value because $A_i\le\frac1{N(N-2)}$. Therefore $t=\frac1{N-2}$. Moreover, $\nm{P_i-P_j}_1=2\sqrt{1-1/n^2}$, and the sum over the pairs gives $n\theta=\sqrt{N/(N-2)}$. So $ns\theta^2=t^2$, and equality holds in the claim.
\end{proof}

The same argument gives equality in Proposition~\ref{dual} for the complements $S(1-P_i)/(N-\mu)$ of every family as in Theorem~\ref{equality}(e) with $\mu<N$. Here $H=S/(N-\mu)$, and the measurement is $(1-P_i)/(N-\mu)$.

\begin{proof}[Proof of Proposition~\ref{quadratic}]
We restrict to the support of $S$. For $i<j$ let $D_{ij}$ be a self-adjoint unitary matrix with $\Tr(A_i-A_j)D_{ij}=\nm{A_i-A_j}_1$. These numbers have the sum $n-2p=n\theta$.

For the pretty good measurement put $C_i=S^{-1/4}A_iS^{-1/4}$. Then $\sum_iC_i=S^{1/2}$ and $\sum_i\nm{C_i}^2=1-\Epg$. For $W=S^{1/4}D_{ij}S^{1/4}$ we have $\nm W^2=\langle S^{1/2}D_{ij},D_{ij}S^{1/2}\rangle\le\Tr S=1$, and therefore $\nm{A_i-A_j}_1=\langle C_i-C_j,W\rangle\le\nm{C_i-C_j}$. We sum over the $\frac{Nn}2$ pairs and use the Cauchy--Schwarz inequality,
\[
 (n\theta)^2\le\frac{Nn}2\sum_{i<j}\nm{C_i-C_j}^2=\frac{Nn}2\Bigl(N\sum_i\nm{C_i}^2-\nm{S^{1/2}}^2\Bigr)=\frac{Nn}2\bigl(N(1-\Epg)-1\bigr).
\]
This is the bound for $\Epg$.

For the other numbers it is enough to consider $1-t^2$ with $t=\Tr T$, by Theorem~\ref{measurements}. We follow \cite{weiner}. Put $B_i=A_iT^{-1/2}$. Then $\sum_i\nm{B_i}^2=\Tr T^{-1}T^2=t$, and $\nm{\sum_iB_i}^2=\Tr ST^{-1}S\ge\frac1t$ by \eqref{cs1}. Moreover, $\nm{A_i-A_j}_1=\langle B_i-B_j,D_{ij}T^{1/2}\rangle\le t^{1/2}\nm{B_i-B_j}$. As before,
\[
 (n\theta)^2\le\frac{Nn}2\,t\sum_{i<j}\nm{B_i-B_j}^2\le\frac{Nn}2\,t\Bigl(Nt-\frac1t\Bigr)=\frac{Nn}2(Nt^2-1).
\]

For the last statement let $0\le r\le1$ and $A_i=\frac1{ND}(1+rX_i)$ with self-adjoint unitary matrices $X_i$ in dimension $D$ that satisfy $\sum_iX_i=0$ and $X_iX_j+X_jX_i=-\frac2n$ for $i\ne j$. They exist for every $N\ge3$, namely $X_i=2P_i-1$ with the projections $P_i$ of the second example in Section~\ref{sec:equality}. The total trace is one, and $S=\frac1D$. The pretty good measurement is $\frac1N(1+rX_i)$ and has the success probability $\frac1N(1+r^2)$, and $T^2=\sum_iA_i^2=\frac{1+r^2}{ND^2}$ shows $(\Tr T)^2=\frac1N(1+r^2)$. From $(X_i-X_j)^2=\frac{2N}n$ we get $\nm{A_i-A_j}_1=\frac rN\sqrt{2N/n}$, and the sum over the pairs gives $\theta=r\sqrt{N/(2n)}$. So both numbers are equal to the bound, and $p=\frac n2(1-\theta)$ takes all values in the given range.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{large}]
The function $h(p)=\frac u{(1+u)p}=\frac{4(1-p/n)}{1+4p(1-p/n)}$ is decreasing on $(0,\frac n2]$, because the numerator decreases and the denominator increases. For $p_N=\frac12\bigl(n-\sqrt{n^2-1}\bigr)$ we have $p_N(n-p_N)=\frac14$, so at $p=p_N$ we have $u=1/n$ and $u/(1+u)=1/N$, and
\[
 h(p_N)=\frac1{Np_N}=\frac{2\bigl(n+\sqrt{n^2-1}\bigr)}N=2-\frac2N+2\sqrt{1-\frac2N}=C_N .
\]
If $\Epg\ge1/N$ or $\Eopt\ge1/N$, then $u/(1+u)\ge1/N$ by Theorem~\ref{measurements}, so $p\ge p_N$, and this error is at most $h(p)\,p\le C_N\,p$. For equally likely states in dimension $d\le N-1$ every measurement satisfies $\sum_i\Tr A_iM_i\le\frac1N\sum_i\Tr M_i=\frac dN$. So $\Eopt\ge1-\frac dN\ge\frac1N$, compare \cite[Corollary~4.4]{xie}.
\end{proof}

\sect{The pretty good measurement for small errors}\label{sec:pgmsmall}

\begin{proof}[Proof of Proposition~\ref{pgmfails}]
Let $m=N-1\ge2$, let $x_1,\dots,x_m$ be the vertices of a regular simplex on the unit sphere of $\R^{m-1}$, so that $\langle x_j,x_k\rangle=-\frac1{m-1}$ for $j\ne k$, and let $\beta>0$. For $\delta>0$ consider the vectors
\[
 v_0=(1,0),\qquad v_j=\delta\bigl(1,\sqrt{(m-1)\beta}\,x_j\bigr)\quad(1\le j\le m)
\]
in $\R\times\R^{m-1}$ and the matrices $v_jv_j^*$. We compute the errors of these $N$ matrices without dividing by the total trace, because the ratio does not depend on it. Put $s=1+(m-1)\beta$, so that $\nm{v_j}^2=s\delta^2$ for $j\ge1$.

Since $\sum_jx_jx_j^*=\frac m{m-1}$ and $\sum_jx_j=0$, the matrix $S=\sum_jv_jv_j^*$ is diagonal with the entry $1+m\delta^2$ in the first coordinate and $m\beta\delta^2$ in the others. For these unnormalized vectors the total weight of correct guesses by the pretty good measurement is $\sum_j\langle v_j,S^{-1/2}v_j\rangle^2$. The term for $v_0$ is $(1+m\delta^2)^{-1}=1-m\delta^2+O(\delta^4)$. For $j\ge1$ we have $\langle v_j,S^{-1/2}v_j\rangle=(m-1)\sqrt{\beta/m}\;\delta+O(\delta^2)$. The total trace is $1+ms\delta^2$. So the error is
\[
 \bigl(ms+m-(m-1)^2\beta\bigr)\delta^2+O(\delta^3)=\bigl(2m+(m-1)\beta\bigr)\delta^2+O(\delta^3).
\]
Two vectors $v,w$ contribute $\frac12\bigl(\sigma-\sqrt{\sigma^2-4\langle v,w\rangle^2}\bigr)$ with $\sigma=\nm v^2+\nm w^2$ to the pair sum. For $v_0$ and $v_j$ this is $\delta^2+O(\delta^4)$. For two different $v_j$ and $v_k$ with $j,k\ge1$ we have $\langle v_j,v_k\rangle=(1-\beta)\delta^2$ and get $\bigl(s-\sqrt{s^2-(1-\beta)^2}\bigr)\delta^2$. As $\delta\to0$ the ratio $\Epg/p$ tends to
\begin{equation}\label{limit}
 \frac{2m+(m-1)\beta}{m+\frac{m(m-1)}2\Bigl(1+(m-1)\beta-\sqrt{m\beta\,(2+(m-2)\beta)}\Bigr)} .
\end{equation}
For $\beta=2m$ the root is $2m(m-1)$ and the big bracket is $1$. The value of \eqref{limit} is then $\frac{4m}{m+1}=4-\frac4N$. This is larger than $C_N=2-\frac2N+2\sqrt{1-\frac2N}$, because $\sqrt{1-\frac2N}<1-\frac1N$.

To find a better value we put $\beta=2m/(w^2-2mw+2m)$ with a number $w$ between $0$ and $1$. For $w=1$ this is the value $\beta=2m$ from above. Then the root in \eqref{limit} is $\beta(m-w)$, and \eqref{limit} becomes
\[
 f(w)=\frac{4\,(w^2-2mw+3m-1)}{(m+1)w^2-4mw+4m} .
\]
The denominator of $f$ is positive, and the derivative of $f$ is a positive multiple of $mw^2-(3m+1)w+2m$. This polynomial is $2m$ at $w=0$ and $-1$ at $w=1$. So its smaller root $w_0=\frac{3m+1-\sqrt{m^2+6m+1}}{2m}$ lies between $0$ and $1$, and a short computation gives $f(w_0)=L_N$. Since $f$ increases on $[0,w_0]$ and decreases on $[w_0,1]$, we have $L_N>f(1)=4-\frac4N$.
\end{proof}

For three states the vectors with $\beta=2m$ are $(1,0)$, $\delta(1,2)$ and $\delta(1,-2)$, and $\Epg/p$ tends to $4-\frac4N=\frac83$ for $\delta\to0$. The bound \eqref{four} of Lee and Lami shows that the best constant for the pretty good measurement lies between $L_N$ and $4$. For $N=2$ the formula gives $L_2=2$, and this is the best constant. Indeed, $\Epg\le2\Eopt=2p$ by \cite{bk}, and for the matrices $1$ and $\delta^2$ in dimension one with $0<\delta\le1$ the ratio $\Epg/p=2/(1+\delta^2)$ tends to $2$ for $\delta\to0$.

\sect{Equality and the supremum}\label{sec:equality}

\begin{proof}[Proof of Theorem~\ref{equality}]
We restrict to the support of $S$, write $n=N-1$ and $t=\Tr T$, and use $D_{ij}$, $\theta$ and $Z_{ij}$ from the proof of Lemma~\ref{weights}. Since $p>0$, we have $0\le\theta<1$ and $u=n(1-\theta^2)>0$.

\emph{\textup{(e)} implies the other statements.} Let $c=\frac{\mu-1}n>0$. Since $\sum_iP_i=\mu$, some $P_i$ is not zero, and then $P_iP_jP_i=cP_i\ne0$ shows that no $P_j$ is zero. So $c\le1$, because $P_iP_jP_i\le P_i$. For $H=S/\mu$ we have $H\ge SP_i/\mu=A_i$, so every measurement satisfies $\sum_i\Tr A_iM_i\le\Tr H=\frac1\mu$. The pretty good measurement is $P_i/\mu$, and its success probability is $\sum_i\Tr SP_i/\mu^2=\frac1\mu$. Therefore $\Eopt=\Epg=1-\frac1\mu$. It remains to show $u=\mu-1$. Then (b) and (d) hold, and (a) and (c) follow from Theorem~\ref{measurements}. Let $i\ne j$ and $Y=(P_i-P_j)^2=P_i+P_j-P_iP_j-P_jP_i$. Then $YP_i=P_i-P_iP_jP_i=(1-c)P_i$, and in the same way $YP_j=(1-c)P_j$. So $Y=(1-c)\Pi$, where $\Pi$ is the projection onto the sum of the ranges of $P_i$ and $P_j$, and $|P_i-P_j|=\sqrt{1-c}\;\Pi$. Moreover,
\[
 \Tr SP_iP_j=\Tr SP_iP_jP_i=c\Tr SP_i,\qquad\text{and by symmetry}\qquad\Tr SP_iP_j=c\Tr SP_j .
\]
Hence $\Tr SP_i=\Tr SP_j$, so all $A_i$ have the same trace, and $(1-c)\Tr S\Pi=\Tr SY=(1-c)\Tr S(P_i+P_j)$. Since $S$ commutes with $P_i-P_j$, we get
\[
 \nm{A_i-A_j}_1=\tfrac1\mu\Tr S\,|P_i-P_j|=\sqrt{1-c}\;\Tr(A_i+A_j),
\]
also when $c=1$. The sum over the pairs is $n\theta=n-2p=n\sqrt{1-c}$. So $\theta^2=1-c$ and $u=n(1-\theta^2)=nc=\mu-1$.

\emph{\textup{(b)} implies \textup{(c)}, and \textup{(c)} implies \textup{(a)}}, by Theorem~\ref{measurements}.

\emph{A common last step for \textup{(a)} and \textup{(d)}.} Suppose we know that there are projections $P_i$ that commute with $S$, such that $A_i=SP_i/\mu$ with $\mu=1+u$, and that
\begin{equation}\label{PD}
 (1+\theta D_{ij})P_j=P_iP_j\qquad(i\ne j).
\end{equation}
Then (e) holds. Indeed, $\sum_iP_i=\mu$ follows by summation. If we multiply \eqref{PD} by its adjoint from the left, we get $(1+\theta^2)P_j+2\theta P_jD_{ij}P_j=P_jP_iP_j$, because $D_{ij}^2=1$. If we multiply \eqref{PD} by $P_j$ from the left, we get $P_j+\theta P_jD_{ij}P_j=P_jP_iP_j$. Twice the second equation minus the first is $P_jP_iP_j=(1-\theta^2)P_j=\frac unP_j=\frac{\mu-1}nP_j$.

\emph{\textup{(a)} implies \textup{(e)}.} If $t^{-2}=1+u$, then equality holds in \eqref{cs1} and in \eqref{cs2}. Equality in \eqref{cs1} means that $S$ is a multiple of $T$, so $T=tS$. Equality in \eqref{cs2} means that $Z_{ij}A_j^{1/2}=\lambda A_iT^{-1}A_j^{1/2}$ for all $i,j$ with one number $\lambda\ge0$, and the values of the two sums give $\lambda=\frac12\sqrt{1+u}=\frac1{2t}$. With $\mu=t^{-2}=1+u$ this is
\begin{equation}\label{eqa}
 2Z_{ij}A_j^{1/2}=\mu A_iS^{-1}A_j^{1/2}.
\end{equation}
For $i=j$ we multiply by $A_i^{1/2}$ from the right and get $A_i=\mu A_iS^{-1}A_i$. So the matrices $P_i=\mu S^{-1/2}A_iS^{-1/2}$ are projections, and $\sum_iP_i=\mu$. From $\sum_iA_i^2=T^2=S^2/\mu$ we get $\sum_iP_iSP_i=\mu S$. Multiplying by $S$ and taking traces,
\[
 \sum_i\Tr SP_iSP_i=\mu\Tr S^2=\sum_i\Tr S^2P_i .
\]
Now $\nm{SP_i-P_iS}^2=2\Tr S^2P_i-2\Tr SP_iSP_i\ge0$ for each $i$, and the sum over $i$ is zero. So $P_i$ commutes with $S$, and $A_i=SP_i/\mu$. We multiply \eqref{eqa} by $A_j^{1/2}\cdot\mu S^{-1}$ from the right. Since $A_j\mu S^{-1}=P_j$ and $\mu A_iS^{-1}=P_i$, the result is $2Z_{ij}P_j=P_iP_j$, which is \eqref{PD} for $i\ne j$.

\emph{\textup{(d)} implies \textup{(e)}.} Suppose $1-\Epg=(1+u)^{-1}$. By \eqref{asquare} and $a^{-2}\le1+u$ we have $a^{-2}=1+u$. So equality holds in \eqref{lyap}, in the inequalities for $y$ and $z$, and in \eqref{cs3}. In particular $r=1$, and $\Tr JQJB=0$ and $\Tr JRJB^2=0$ for $J=R-\frac1a$. Since $B$ is invertible, this means $QJ=0$ and $RJ=0$. So $R=\Pi/a$ with a projection $\Pi$, and $Q\Pi=Q$. From $\Pi B+B\Pi=2aQ$ we get $(1-\Pi)B\Pi=0$. So $\Pi$ commutes with $B$, and $Q=B\Pi/a$. Hence $G=B^2\Pi/a^2$ and $G^2=B^2G/a^2$. In blocks the last equation says $X_i^*SX_j=a^{-2}X_i^*A_iX_j$ for all $i,j$. We multiply by $X_i$ from the left and by $X_j^*$ from the right, sum over $j$ and cancel $S$. With $\mu=a^{-2}=1+u$ this gives $A_iS=\mu A_i^2$. The right side is self-adjoint, so $A_i$ commutes with $S$. If $P_i$ denotes the projection onto the support of $A_i$, we get $SP_i=\mu A_i$. Equality in \eqref{cs3} means $Z_{ij}X_j=\lambda X_iR_{ij}$ with $\lambda=\frac12\sqrt{1+u}=\frac1{2a}$. From $G=B^2\Pi/a^2=B^2R/a$ we get $R_{ij}=a(X_i^*X_i)^{-1}X_i^*X_j$. Since $X_i(X_i^*X_i)^{-1}X_i^*=P_i$, this gives $2Z_{ij}X_j=P_iX_j$. The range of $X_j$ is the range of $P_j$, so \eqref{PD} follows.

\emph{The range of $\mu$.} Let (e) hold and $c=\frac{\mu-1}n$. For $i\ne j$ the operator $U_{ij}=c^{-1/2}P_iP_j$ is a partial isometry from the range of $P_j$ onto the range of $P_i$. The equation $P_i\bigl(\sum_kP_k\bigr)P_j=\mu P_iP_j$ becomes
\begin{equation}\label{isom}
 \sum_{k\ne i,j}U_{ik}U_{kj}=\nu\,U_{ij},\qquad\nu=(\mu-2)c^{-1/2}.
\end{equation}
The left side is a sum of $N-2$ partial isometries, and $U_{ij}$ has operator norm one because $P_j\ne0$. So $|\nu|\le N-2$. This says $n(\mu-2)^2\le(n-1)^2(\mu-1)$, or $(n\mu-N)(\mu-N)\le0$. Hence $\frac Nn\le\mu\le N$. If $\mu<N$, then $c<1$, and $P_iP_jP_i=cP_i$ shows that the ranges of $P_i$ and $P_j$ meet only in $0$. On an eigenspace of $S$ of dimension $d$ all $P_i$ have the same rank $r$, because of the partial isometries. So $2r\le d$, and the trace of $\sum_iP_i=\mu$ gives $\mu=\frac{Nr}d\le\frac N2$.
\end{proof}

\paragraph{Examples.}
Let $N>d$ and let $v_1,\dots,v_N$ be unit vectors in $\C^d$ with $\sum_iv_iv_i^*=\frac Nd$ and with $|\langle v_i,v_j\rangle|$ equal for all $i\ne j$. This is an equiangular tight frame, and the common value of $|\langle v_i,v_j\rangle|^2$ is $\frac{N-d}{d(N-1)}$. The weighted states $A_i=\frac1Nv_iv_i^*$ satisfy (e) with $\mu=N/d$. For $d=N-1$ this is the regular simplex, where $\Eopt=1/N$ and $p=p_N$. So $\Eopt=C_N\,p$, and the constant in Theorem~\ref{main} is best possible. This example is from \cite{ll}.

Not every example comes from an equiangular tight frame. The following construction is known in the theory of equi-isoclinic subspaces \cite{ls,fgi}. Let $n_1,\dots,n_N$ be the vertices of a regular simplex on the unit sphere in $\R^{N-1}$, and let $\Gamma_1,\dots,\Gamma_{N-1}$ be self-adjoint matrices with $\Gamma_k\Gamma_l+\Gamma_l\Gamma_k=2\delta_{kl}$. The projections $P_i=\frac12\bigl(1+\sum_kn_{i,k}\Gamma_k\bigr)$ satisfy $\sum_iP_i=\frac N2$ and $P_iP_jP_i=\frac12\bigl(1-\frac1{N-1}\bigr)P_i=\frac{N-2}{2(N-1)}P_i$. So they satisfy the conditions in (e) with $\mu=N/2$ for every $N\ge3$, and $\Eopt=1-\frac2N$ for the corresponding equally likely states. For $N=5$ the matrices $\Gamma_k$ can be chosen of size four, and then these are states of rank two in $\C^4$. No equiangular tight frame has $\mu=N/d=5/2$ with $N=5$, because $\C^2$ contains at most four equiangular lines.

\paragraph{Few states.}
For $N=3$ there is one summand in \eqref{isom}, so $|\nu|=1$ and $2(\mu-2)^2=\mu-1$. The solutions are $\mu=\frac32$ and $\mu=3$. They occur for the trine and for three equal states. So for three states the bound $u/(1+u)$ is attained only for $p=0$, $p=1-\frac{\sqrt3}2$ and $p=1$. For $N=4$ we identify the ranges of $P_2,P_3,P_4$ with the range of $P_1$ by means of $U_{12},U_{13},U_{14}$. Then $U_{23},U_{24},U_{34}$ become unitary matrices $V_1,V_2,V_3$, and \eqref{isom} gives $V_1+V_2=\nu$, $V_1^*+V_3=\nu$, $V_2^*+V_3^*=\nu$ and $1+V_2V_3^*=\nu V_1$. Hence $V_2=\nu-V_1$ and $V_3^*=\nu-V_1$, and $V_1+V_1^*=\nu$ from the third equation. So $V_2=V_3^*=V_1^*$, and the last equation is $1+(V_1^*)^2=\nu V_1$. Since $V_1^*$ is a root of $z^2-\nu z+1$, we get $\nu V_1^*=\nu V_1$. If $\nu\ne0$, then $V_1=V_1^*=\frac\nu2$ and $\nu=\pm2$. So $\nu\in\{0,2,-2\}$ and $\mu\in\{2,4,\frac43\}$. These values occur for the four states of a qubit at the vertices of a regular tetrahedron on the Bloch sphere, for four equal states, and for the regular simplex.

\begin{proof}[Proof of Theorem~\ref{supremum}]
For $p>0$ we have $u<4p$, so all four numbers are smaller than $4p/(1+4p)$ by Theorem~\ref{measurements}. For the converse it is enough to consider $\Eopt$, which is the smallest of them. We use tight frames of equally likely pure states, as Yates does in \cite{yates}, but here the overlaps must be small.

Let $\varrho>4p$ be rational. Choose integers $d<N$ with $N/d=1+\varrho$ and let $F$ be a random subset of $\mathbb Z/N$ with $d$ elements. For $x\in\mathbb Z/N$ let $v_x=d^{-1/2}(e^{2\pi\mathrm ikx/N})_{k\in F}$. These are $N$ unit vectors in $\C^d$ with $\sum_xv_xv_x^*=\frac Nd$. For $x\ne y$ the inner product $\langle v_x,v_y\rangle$ is the mean of $e^{2\pi\mathrm ik(y-x)/N}$ over $k\in F$, and the mean over all $k\in\mathbb Z/N$ is zero. By Hoeffding's inequality, which also holds for sampling without replacement \cite[Theorems~2 and~4]{hoeffding}, a mean of $d$ values in $[-1,1]$ deviates from its expectation by more than $\tau$ to one side with probability at most $e^{-d\tau^2/2}$. We apply this to the real and to the imaginary part. So the probability that for one of the $N-1$ differences $y-x$ one of these parts exceeds $\tau$ in absolute value is at most $4Ne^{-d\tau^2/2}$. For $\tau^2=3d^{-1}\log(4N)$ this is less than one. So for every admissible $d$ there is a set $F$ with $|\langle v_x,v_y\rangle|^2\le2\tau^2$ for all $x\ne y$, and $\tau\to0$ for $d\to\infty$ with $N/d$ fixed.

Take the equally likely states $A_x=\frac1Nv_xv_x^*$. The measurement $\frac dNv_xv_x^*$ and the bound $A_x\le\frac1N$ show that $\Eopt=1-\frac dN=\frac\varrho{1+\varrho}$. Their pair sum is $p'=\frac1N\sum_{x<y}\bigl(1-\sqrt{1-c_{xy}}\bigr)$ with $c_{xy}=|\langle v_x,v_y\rangle|^2$. For $0\le c\le1$ we have $\frac c2\le1-\sqrt{1-c}\le\frac c2(1+c)$, and $\sum_{x\ne y}c_{xy}=\frac{N^2}d-N=N\varrho$. Hence
\[
 \frac\varrho4\le p'\le(1+2\tau^2)\,\frac\varrho4 .
\]
In particular $p'>p$. Let $\kappa=p/p'$ and let $w$ be a unit vector orthogonal to $\C^d$. The $N+1$ weighted states $\kappa A_x$ and $(1-\kappa)ww^*$ have total trace one, the pair sum $\kappa p'=p$ and the least error $\kappa\frac\varrho{1+\varrho}$. This tends to $\frac{4p}\varrho\cdot\frac\varrho{1+\varrho}=\frac{4p}{1+\varrho}$ for $d\to\infty$. Since $\varrho$ may be as close to $4p$ as we like, the supremum is $\frac{4p}{1+4p}$.
\end{proof}

\sect{Open questions}\label{sec:open}

\paragraph{The middle range.} For $N\ge4$ and $p_N<p<p_N'$ the supremum of $\Eopt$ for given $p$ is not known in general. The best upper bounds that we know are those in \eqref{pieces}, and they are attained at the points where equality holds in Theorem~\ref{measurements} or in Proposition~\ref{dual}. For $N=4$ this is the case only at $p=\frac{3-\sqrt6}2=0.2752\ldots$, where the largest value is $\frac12$. It belongs to the four states of a qubit at the vertices of a regular tetrahedron on the Bloch sphere. One could guess that the set of all pairs $(p,\Eopt)$ is a polygon for $N=4$, with vertices at this point, at the points in the proof of Theorem~\ref{region} and at the point $\bigl(1-\frac{\sqrt3}2,\frac13\bigr)$ of the trine with a zero matrix. This is false. Let $\Pi$ be the projection onto the first two coordinates in $\C^3$ and
\[
 A_0=\tfrac15\Pi,\qquad A_k=\tfrac15v_kv_k^*,\quad v_k=\Bigl(\sqrt{\tfrac25}\cos\tfrac{2\pi k}3,\ \sqrt{\tfrac25}\sin\tfrac{2\pi k}3,\ \sqrt{\tfrac35}\Bigr)\quad(k=1,2,3).
\]
The measurement $\frac23\Pi,\ \frac59v_kv_k^*$ and the bound $A_i\le\frac15$ show $\Eopt=\frac25$, and a short computation gives $p=\frac3{25}(10-\sqrt{21}-\sqrt{15})=0.1853\ldots$ This point lies above the segment from the trine to the tetrahedron, whose height there is $0.3939\ldots$ The complements in the sense of Proposition~\ref{dual} give two more points on the other side of the tetrahedron. For $\frac17(1-\Pi),\frac17(1-v_kv_k^*)$ we have $\Eopt=\frac47$ and $p=\frac3{35}(15-\sqrt{21}-\sqrt{15})=0.5609\ldots$, and for the matrices $\frac15,\frac15(1-P_1),\frac15(1-P_2),\frac15(1-P_3)$ with the projections $P_i$ of the trine we have $\Eopt=\frac35$ and $p=\frac3{10}(4-\sqrt3)=0.6803\ldots$ The first of these three points is not on the boundary. For $A_0=\frac{39}{200}\Pi$ and $A_k=\frac{61}{300}v_kv_k^*$ the matrix $H=\operatorname{diag}\bigl(\frac{39}{200},\frac{39}{200},\frac{7137}{34100}\bigr)$ satisfies $H\ge A_i$ for all $i$, because $v_k^*H^{-1}v_k=\frac{300}{61}$. So $\Eopt\ge1-\Tr H=\frac{3416}{8525}=0.4007\ldots$, and $p=0.1855\ldots$ This point lies above the segments between the points that we have mentioned. The segment from the trine to it has at $p=0.1853\ldots$ a height of at least $0.4004\ldots$, so it passes above $(0.1853\ldots,\frac25)$. Since the set of all pairs is convex, $(0.1853\ldots,\frac25)$ is an inner point. In Figure~\ref{fig:four} the boundary passes through the narrow strip. The upper edge of the strip consists of the bounds in Theorem~\ref{measurements} and in Proposition~\ref{dual}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=5.9cm,y=7.4cm,baseline=0]
\fill[mist] (0,0) -- (0.085786,0.25) -- (0.133975,0.333333) -- (0.185333,0.4) -- (0.275255,0.5) -- (0.560952,0.571429) -- (0.680385,0.6) -- (0.792893,0.625) -- (1,0.666667) -- (1.5,0.75) -- cycle;
\draw[sky,line width=1pt] plot[domain=0:1.5,samples=160] (\x,{4*\x*(1-\x/3)/(1+4*\x*(1-\x/3))});
\fill[sand] (0.085786,0.25) -- (0.133975,0.333333) -- (0.185333,0.4) -- (0.275255,0.5) -- (0.560952,0.571429) -- (0.680385,0.6) -- (0.792893,0.625)
 -- plot[domain=0.792893:0.275255,samples=60] (\x,{1-((sqrt(3)*(1-2*\x/3)+sqrt(3*(1-2*\x/3)*(1-2*\x/3)+16))/8)^2})
 -- plot[domain=0.275255:0.085786,samples=60] (\x,{4*\x*(1-\x/3)/(1+4*\x*(1-\x/3))}) -- cycle;
\draw[ink!55,->] (0,0) -- (1.6,0) node[below left,font=\small,inner sep=5pt] {$p$};
\draw[ink!55,->] (0,0) -- (0,0.86) node[left,font=\small] {$\Eopt$};
\foreach \x/\l in {0.085786/{$\frac{3-2\sqrt2}2$},0.275255/{$\frac{3-\sqrt6}2$},0.792893/{$\frac{3-\sqrt2}2$},1/{$1$},1.5/{$\frac32$}} {\draw[ink!55] (\x,0) -- (\x,-0.012) node[below,font=\small,ink] {\l};}
\foreach \y/\l in {0.25/{$\frac14$},0.5/{$\frac12$},0.625/{$\frac58$},0.75/{$\frac34$}} {\draw[ink!55] (0,\y) -- (-0.014,\y) node[left,font=\small,ink] {\l};}
\node[font=\small,ink] at (0.62,0.735) {$u/(1+u)$};
\draw[ink,line width=1.4pt,line join=round] (0,0) -- (0.085786,0.25);
\draw[ink,line width=1.4pt,line join=round] (0.792893,0.625) -- (1,0.666667) -- (1.5,0.75) -- (0,0);
\foreach \x/\y in {0.085786/0.25,0.133975/0.333333,0.185333/0.4,0.275255/0.5,0.560952/0.571429,0.680385/0.6,0.792893/0.625,1/0.666667,1.5/0.75} {\fill[ink] (\x,\y) circle (2pt);}
\node[below right,xshift=2pt,font=\small] at (0.085786,0.25) {simplex};
\node[below right,xshift=2pt,font=\small] at (0.133975,0.333333) {trine};
\node[below right,xshift=2pt,font=\small] at (0.275255,0.5) {tetrahedron};
\node[below right,xshift=1pt,font=\small] at (0.792893,0.625) {$\frac18(1-P_i)$};
\node[above=3pt,font=\small] at (1.5,0.75) {equal states};
\end{tikzpicture}\hfill
\begin{tikzpicture}[x=19cm,y=20cm,baseline=4.72cm]
\begin{scope}
\clip (0.07,0.236) rectangle (0.295,0.52);
\fill[mist] (0,0) -- (0.085786,0.25) -- (0.133975,0.333333) -- (0.185333,0.4) -- (0.275255,0.5) -- (0.560952,0.571429) -- (0.5,0.2) -- (0,0);
\draw[sky,line width=1pt] plot[domain=0.05:0.32,samples=80] (\x,{4*\x*(1-\x/3)/(1+4*\x*(1-\x/3))});
\fill[sand] (0.085786,0.25) -- (0.133975,0.333333) -- (0.185333,0.4) -- (0.275255,0.5) -- (0.560952,0.571429)
 -- plot[domain=0.560952:0.275255,samples=60] (\x,{1-((sqrt(3)*(1-2*\x/3)+sqrt(3*(1-2*\x/3)*(1-2*\x/3)+16))/8)^2})
 -- plot[domain=0.275255:0.085786,samples=60] (\x,{4*\x*(1-\x/3)/(1+4*\x*(1-\x/3))}) -- cycle;
\draw[ink,line width=1.4pt] (0,0) -- (0.085786,0.25);
\end{scope}
\draw[ink!35] (0.07,0.236) rectangle (0.295,0.52);
\foreach \x/\y in {0.085786/0.25,0.133975/0.333333,0.185333/0.4,0.275255/0.5} {\fill[ink] (\x,\y) circle (2pt);}
\node[right=3pt,font=\small] at (0.085786,0.25) {simplex};
\node[below right,xshift=1pt,font=\small] at (0.133975,0.333333) {trine};
\node[below right,xshift=1pt,font=\small] at (0.185333,0.4) {$(0.1853,\frac25)$};
\node[left=2pt,font=\small] at (0.275255,0.503) {tetrahedron};
\end{tikzpicture}
\caption{Four states. Left: all points of the blue region occur as pairs $(p,\Eopt)$, and the dark lines belong to the boundary of the set of all pairs. The light curve is the bound $u/(1+u)$. Right: the part between the simplex and the tetrahedron, enlarged. In the narrow orange strip, which is less than $0.012$ high, we do not know exactly which points occur. On the left the points without a label are the three examples with exact values in the text and the point $(1,\frac23)$ of three equal states and a zero matrix.}
\label{fig:four}
\end{figure}

\paragraph{The square measurement.} This measurement needs no optimization, and it seems to have the same constant. For $N=3,4,5,6$ the largest ratio $\Esq/p$ that \texttt{checks/search\_square.py} found agrees with $C_N$ to eight digits. For $N=7$ it was smaller than $C_7$, which the regular simplex attains. We conjecture that $\Esq\le C_N\,p$ for all $N\ge3$. This would be stronger than Theorem~\ref{main}. For $N=2$ it is false. Li, Zheng and Jiang proved $1-\Esq\ge2(1-\Eopt)^{3/2}/\bigl(1+(1-\Eopt)^{1/2}\bigr)$ for total trace one \cite[Theorem~1 with $q=2$]{lzj}. The right side is a convex function of $1-\Eopt$ with slope $\frac54$ at $1$, so $\Esq\le\frac54\Eopt$. With Theorem~\ref{main} we get $\Esq\le\frac54C_N\,p$, which for $N\le5$ is better than the factor $4$ from Theorem~\ref{measurements}.

\paragraph{The pretty good measurement.} Which constant is best for $\Epg$ and fixed $N\ge3$? A similar search with \texttt{checks/search\_pretty.py} for $N\le7$ found no ratio larger than $L_N$. We conjecture that $\Epg\le L_N\,p$ for all $N$.

\paragraph{One state against the others.} Audenaert and Mosonyi also compare $p$ with the number $\Delta=\sum_i\err(A_i,S-A_i)$ and conjecture $\Delta\le c\,p$ with a constant that depends on $N$ only \cite[Conjecture~5.4]{am}. Since $\Delta\le2\Eopt$ \cite[Theorem~5.2]{am}, Theorem~\ref{main} implies this with $c=2C_N$. Their numerical simulations suggested $c=4$ in the normalization of Conjecture~5.4. (The sum in their formula (61) runs over ordered pairs, which would double the constant.) For $N\ge4$ the constant $4$ is too small. We take four matrices $A_i=v_iv_i^*$, and zero matrices if $N>4$. Their total trace is not one, but both sides are homogeneous. For
\[
 v_1=(2,1,0),\quad v_2=(0,1,2),\quad v_3=(1,-1,0),\quad v_4=(0,-1,1)
\]
one finds $\Delta=19-2\sqrt7-\sqrt{97}=3.859\ldots$ and $4p=84-24\sqrt5-8\sqrt6-4\sqrt3=3.810\ldots$ The best constant for $\Delta$ is not known for any $N\ge3$. In the other direction Audenaert and Mosonyi proved $\Eopt\le\Delta$ \cite[Theorem~5.2]{am}. A theorem of R\o dgaard on tests that separate the states \cite[Theorem~1.1]{roedgaard2}, applied to the $N$ questions whether the state is $\rho_i$, gives the better bound $\Eopt\le\frac12\bigl(1+\sqrt{1-2/N}\,\bigr)\Delta$.

\paragraph{Infinite dimension.} All spaces in this paper have finite dimension. The bounds for $\Eopt$ extend to trace-class operators on a separable Hilbert space by approximation, because $\Eopt$ and $p$ are continuous in the trace norm. We have not written out the extension of the other statements.

\sect{Formal verification}\label{sec:lean}

The archive \cite{archive} contains proofs in Lean~4.37.1 with the library Mathlib at version 4.37.1. In the inequalities the matrices have entries in $\R$ or $\C$. The statements about the set of all pairs and about best constants are formulated for complex matrices. Table~\ref{tab:lean} lists the main statements. All of them are free of unproved assumptions and depend only on the three standard axioms of Lean. There is also a Lean proof of the theorem of Lee and Lami with the factor $4$ on the platform Prove2Me, for a statement written by Iris Ye \cite{ye}.

\begin{table}[!htp]
\centering\small
\begin{tabular}{@{}ll@{}}
\toprule
Statement in the paper & Theorem in Lean, with its file\\
\midrule
Theorem~\ref{main} & \texttt{isLeast\_simplexConst} in \texttt{PairAll}\\
Theorem~\ref{main}, inequality & \texttt{optError\_le\_simplexConst\_mul} in \texttt{PairRegionAll}\\
Theorem~\ref{main}, inequality for $N\ge5$ & \texttt{optError\_le\_mul\_pairSum} in \texttt{PairAll}\\
Theorem~\ref{region}, inequalities & \texttt{optError\_bounds} in \texttt{PairRegionAll}\\
Theorem~\ref{region}, largest values & \texttt{isGreatest\_errorRegion} in \texttt{PairRegionAll}\\
Corollary~\ref{three} & \texttt{errorRegion\_three} in \texttt{PairRegion}\\
Corollary~\ref{tournament} & \texttt{exists\_measurement\_of\_tournament},\\
 & \quad \texttt{isLeast\_tournamentConst} in \texttt{PairTournament}\\
Lemma~\ref{blocks} & \texttt{exists\_blockForm} in \texttt{PairStates}\\
Lemma~\ref{pairbound} & \texttt{two\_rtr\_le\_pairError} in \texttt{PairHalf}\\
Proposition~\ref{criterion}, if $J$ exists for every $X$ & \texttt{optError\_le\_of\_cert} in \texttt{PairLinear}\\
Lemma~\ref{local} & \texttt{certT\_posSemidef} in \texttt{PairLocal}\\
Lemma~\ref{pinching}, Proposition~\ref{forms}, as used & \texttt{exists\_certificate} in \texttt{PairSpectral}\\
Proposition~\ref{positive} & \texttt{formG\_nonneg} in \texttt{PairFormG},\\
 & \quad \texttt{formT\_nonneg} in \texttt{PairFormT}\\
Lower bound \eqref{lower} & \texttt{pairSum\_le\_optError} in \texttt{PairRegion}\\
The bound \eqref{lower} is best possible & \texttt{isLeast\_errorRegion} in \texttt{PairRegionAll}\\
Bound \eqref{random} & \texttt{optError\_le\_random\_pair} in \texttt{PairRegion}\\
The set of all pairs is convex for every $N$ & \texttt{convex\_errorRegion} in \texttt{PairRegion}\\
Proposition~\ref{majorant} & \texttt{HasMajorants.mul\_optError\_le} in \texttt{PairMajorant}\\
Proposition~\ref{certificate}, $N=3$ & \texttt{majorants\_three} in \texttt{PairThree}\\
Proposition~\ref{certificate}, $N=4$ & \texttt{majorants\_four} in \texttt{PairFour}\\
Theorem~\ref{measurements}, $\Eopt$ & \texttt{optError\_le\_tradeoff} in \texttt{PairBound}\\
Theorem~\ref{measurements}, $\Eopt\le\Esq$ & \texttt{optError\_le\_squareMeas} in \texttt{PairOptimal}\\
Theorem~\ref{measurements}, $\Esq\le1-(\Tr T)^2$ & \texttt{squareMeas\_le} in \texttt{PairSquare}\\
Theorem~\ref{measurements}, $1-(\Tr T)^2$ & \texttt{one\_sub\_sq\_rtr\_rootSq\_le} in \texttt{PairRoot}\\
Theorem~\ref{measurements}, $\Epg$ & \texttt{prettyGood\_le\_tradeoff} in \texttt{PairSupport}\\
Proposition~\ref{dual}, upper bound & \texttt{optError\_le\_dualBound} in \texttt{PairDual}\\
Proposition~\ref{quadratic}, $1-(\Tr T)^2$ & \texttt{one\_sub\_sq\_rtr\_rootSq\_le\_quadBound}\\
 & \quad in \texttt{PairQuadratic}\\
Proposition~\ref{quadratic}, $\Epg$ & \texttt{prettyGood\_le\_quadBound} in \texttt{PairQuadratic}\\
Corollary~\ref{large} & \texttt{prettyGood\_le\_simplexConst} in \texttt{PairSupport}\\
$1-\Tr T\le1-(1+4p)^{-1/2}\le2p$ & \texttt{audenaert\_mosonyi} in \texttt{PairRoot}\\
Equiangular tight frames, $\Eopt=1-\frac dN=\frac u{1+u}$ & \texttt{optError\_frameStates} in \texttt{PairFrame}\\
Regular simplex for every $N$, $\Eopt=C_N\,p$ & \texttt{optError\_simplexVec} in \texttt{PairBest}\\
Formula \eqref{helstrom} & \texttt{pairError\_eq} in \texttt{PairHelstrom}\\
\bottomrule
\end{tabular}
\caption{The main statements that are verified in Lean. All names belong to the namespace \texttt{PairErrors}.}
\label{tab:lean}
\end{table}

Lean and the text differ in the following points. In Lean the errors are defined as infima over all measurements and tests, and the formula with the trace norm is a theorem. The proof of Theorem~\ref{main} for $N\ge5$ in Lean follows Section~\ref{sec:sharp}, except for the last step. For Proposition~\ref{positive} Lean completes the squares in $y$ and $z$ and proves that the remaining forms in $v$ and $w$ are positive semidefinite, with the zeros at $x=0$, $x=1$ and $x=x_0$ as explicit factors. So it needs only determinants of size two and no argument by continuity. In Lean, Corollary~\ref{tournament} is proved by separating a point from a closed convex set and not by the minimax theorem. The proof of Theorem~\ref{measurements} in Lean is an earlier and longer version of the argument in Section~\ref{sec:bound}. For the bounds by $u/(1+u)$ it treats singular matrices by adding noise and taking a limit and not by restriction to the support, and so does the proof of Proposition~\ref{majorant} in Lean. The bound \eqref{lower} is proved in Lean with explicit tests for the pairs. Tyson's theorem that $1-\Tr T$ is the minimum $\Gamma^*$ is quoted and not formalized. The certificates are checked in Lean by a small program that is itself proved correct and is evaluated by the kernel. It uses an approximate factorization of $R$ with a diagonally dominant remainder and not the elimination used by \texttt{verify.py}.

The following is proved on paper only: the bound of Qiu and Li before \eqref{lower}, the remark on commuting matrices in the introduction, that Corollary~\ref{three} is also exact for equally likely states, the inequality $D_s\le u$ for equally likely pure states, the consequences for \eqref{newton}, the case of equality in Proposition~\ref{dual} and the remark after its proof, the characterization of equality at the upper endpoint after Theorem~\ref{measurements}, the comparisons in \eqref{threebounds} and \eqref{pieces}, the failure of the two bounds for the explicit measurements, the comparison after Proposition~\ref{quadratic}, the failure of the quadratic-form argument for $N=3,4$ after Proposition~\ref{positive}, the last statement of Proposition~\ref{quadratic}, the last sentence of Corollary~\ref{large} and the remark on the dimension after it, Remarks~\ref{converse} and~\ref{complements}, Lemma~\ref{weights}, Remark~\ref{harmonic}, Proposition~\ref{pgmfails} with the remarks after its proof, Theorem~\ref{equality} apart from statement (b) for equiangular tight frames, the second example and the discussion of few states in Section~\ref{sec:equality}, Theorem~\ref{supremum}, and the remarks in Section~\ref{sec:open}.

\sect{Origin and use of AI}\label{sec:origin}

The question for fixed $N$ is taken from the paper of Lee and Lami \cite{ll}. Mohan Kolli asked for new problems in quantum information that build on earlier work or open new directions. Claude (Anthropic) searched the literature, chose this question, found the proofs and the certificates, and wrote the Lean proofs, the programs and the text. The operator $J$ in Section~\ref{sec:sharp} came out of a numerical search with semidefinite programs. The first proofs for $N\ge5$ treated $N=5$ and $N\ge6$ separately, with interval arithmetic for $N\ge6$. They were then replaced by the proof given here. Separate AI sessions that had not written the proofs tried to refute the statements, compared the Lean statements with the text and searched for earlier work. One of them found the idea of Proposition~\ref{dual}. No specialist has read the paper.

\begingroup
\linespread{1}
\endgroup

\small
\begin{thebibliography}{99}
\raggedright\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}
\bibitem{ak} K.~M.~R.~Audenaert and F.~Kittaneh, \emph{Problems and conjectures in matrix and operator inequalities}, Banach Center Publ. \textbf{112} (2017), 15--31, \href{https://arxiv.org/abs/1201.5232}{arXiv:1201.5232}.
\bibitem{am} K.~M.~R.~Audenaert and M.~Mosonyi, \emph{Upper bounds on the error probabilities and asymptotic error exponents in quantum multiple state discrimination}, J. Math. Phys. \textbf{55} (2014), 102201, \href{https://arxiv.org/abs/1401.7658}{arXiv:1401.7658}.
\bibitem{bae} J.~Bae, \emph{Structure of minimum-error quantum state discrimination}, New J. Phys. \textbf{15} (2013), 073037, \href{https://arxiv.org/abs/1210.2845}{arXiv:1210.2845}.
\bibitem{bk} H.~Barnum and E.~Knill, \emph{Reversing quantum dynamics with near-optimal quantum and classical fidelity}, J. Math. Phys. \textbf{43} (2002), 2097--2106.
\bibitem{bcgr} J.~B\'eguinot, W.~Cheng, S.~Guilley and O.~Rioul, \emph{Be my guess: guessing entropy vs.\ success rate for evaluating side-channel attacks of secure chips}, 25th Euromicro Conference on Digital System Design (2022), 496--503, \href{https://doi.org/10.1109/DSD57027.2022.00072}{doi:10.1109/DSD57027.2022.00072}.
\bibitem{briel} Briel (no first name given), \emph{Sharp constants for the Audenaert--Kittaneh trace-root and block-matrix inequalities}, Zenodo (28 November 2026), \href{https://doi.org/10.5281/zenodo.24634769}{doi:10.5281/zenodo.24634769}.
\bibitem{bnv} N.~Brunner, M.~Navascu\'es and T.~V\'ertesi, \emph{Dimension witnesses and quantum state discrimination}, Phys. Rev. Lett. \textbf{110} (2013), 150501, \href{https://arxiv.org/abs/1209.5643}{arXiv:1209.5643}.
\bibitem{cps} A.~Chaturvedi, M.~Paw\l owski and D.~Saha, \emph{Epistemic incompleteness of quantum theory}, Phys. Rev. A \textbf{113} (2026), 042445, \href{https://arxiv.org/abs/2110.13124}{arXiv:2110.13124}.
\bibitem{chsaha} A.~Chaturvedi and D.~Saha, \emph{Quantum prescriptions are more ontologically distinct than they are operationally distinguishable}, Quantum \textbf{4} (2020), 345, \href{https://arxiv.org/abs/1909.07293}{arXiv:1909.07293}.
\bibitem{chen} S.~Chen, \emph{Exact quantum bound for three-state discrimination profiles via a universal quartic polynomial POVM}, Zenodo (27 November 2026), \href{https://doi.org/10.5281/zenodo.24587266}{doi:10.5281/zenodo.24587266}.
\bibitem{cl} H.-C.~Cheng and P.-C.~Liu, \emph{Multiple quantum hypothesis testing: one-shot pairwise bounds and sharp asymptotics}, \href{https://arxiv.org/abs/2606.06246}{arXiv:2606.06246} (2026).
\bibitem{eriksson} L.~Eriksson, \emph{Complete resolution of the Audenaert--Kittaneh quantum hypothesis testing conjecture and its companion block-matrix inequality}, Zenodo (20 December 2026, dated 14 December), \href{https://doi.org/10.5281/zenodo.25440348}{doi:10.5281/zenodo.25440348}.
\bibitem{eriksson2} L.~Eriksson, \emph{Sharp resolution of Audenaert--Kittaneh Conjecture 8 via a master cubic-Lyapunov trace inequality}, version~1.0.0, 13 December 2026, \href{https://github.com/lluiseriksson/audenaert-kittaneh-cubic-lyapunov}{github.com/lluiseriksson/audenaert-kittaneh-cubic-lyapunov}. The inequality used here is not in the later paper \cite{eriksson}.
\bibitem{fan} J.~Fan, \emph{Obscure conjectures resolved (v1.3.0): sixteen open conjectures formally verified in standalone Lean 4}, Zenodo (29 November 2026), \href{https://doi.org/10.5281/zenodo.24655465}{doi:10.5281/zenodo.24655465}.
\bibitem{fgi} M.~Fickus, E.~Gomez-Leos and J.~W.~Iverson, \emph{Radon--Hurwitz Grassmannian codes}, IEEE Trans. Inform. Theory \textbf{71} (2025), 3203--3213, \href{https://arxiv.org/abs/2404.06417}{arXiv:2404.06417}.
\bibitem{hjsww} P.~Hausladen, R.~Jozsa, B.~Schumacher, M.~Westmoreland and W.~K.~Wootters, \emph{Classical information capacity of a quantum channel}, Phys. Rev. A \textbf{54} (1996), 1869--1876.
\bibitem{hw} P.~Hausladen and W.~K.~Wootters, \emph{A `pretty good' measurement for distinguishing quantum states}, J. Mod. Opt. \textbf{41} (1994), 2385--2390.
\bibitem{havas} T.~Havas, H.-Y.~Lin and E.~Rosnes, \emph{A spectrum-based converse for quantum state discrimination and its applications to classical-quantum channel coding}, \href{https://arxiv.org/abs/2610.06840}{arXiv:2610.06840} (2026).
\bibitem{hls} P.~Hayden, D.~Leung and G.~Smith, \emph{Multiparty data hiding of quantum information}, Phys. Rev. A \textbf{71} (2005), 062339.
\bibitem{helstrom} C.~W.~Helstrom, \emph{Quantum detection and estimation theory}, Academic Press, New York, 1976.
\bibitem{hoeffding} W.~Hoeffding, \emph{Probability inequalities for sums of bounded random variables}, J. Amer. Statist. Assoc. \textbf{58} (1963), 13--30.
\bibitem{holevo} A.~S.~Holevo, \emph{Statistical decision theory for quantum systems}, J. Multivariate Anal. \textbf{3} (1973), 337--394.
\bibitem{holevo2} A.~S.~Holevo, \emph{On asymptotically optimal hypothesis testing in quantum statistics}, Theory Probab. Appl. \textbf{23} (1978), 411--415.
\bibitem{jops} V.~Jak\v{s}i\'c, Y.~Ogata, C.-A.~Pillet and R.~Seiringer, \emph{Quantum hypothesis testing and non-equilibrium statistical mechanics}, Rev. Math. Phys. \textbf{24} (2012), 1230002, \href{https://arxiv.org/abs/1109.3804}{arXiv:1109.3804}.
\bibitem{archive} M.~Kolli, \emph{The sharp constant for reducing quantum state discrimination to pairs: Lean~4 formalization and programs}, Zenodo, 2026, \href{https://doi.org/10.5281/zenodo.25661201}{doi:10.5281/zenodo.25661201}.
\bibitem{ll} K.-Y.~Lee and L.~Lami, \emph{Sharp pairwise reduction for quantum hypothesis testing}, \href{https://arxiv.org/abs/2609.28440}{arXiv:2609.28440} (2026).
\bibitem{ls} P.~W.~H.~Lemmens and J.~J.~Seidel, \emph{Equi-isoclinic subspaces of Euclidean spaces}, Indag. Math. \textbf{35} (1973), 98--107.
\bibitem{lzj} B.~Li, G.~Zheng and L.~Jiang, \emph{Advancing the theory of pretty good quantum operations}, 2026, \href{https://arxiv.org/abs/2611.31207}{arXiv:2611.31207}.
\bibitem{li} K.~Li, \emph{Discriminating quantum states: the multiple Chernoff distance}, Ann. Statist. \textbf{44} (2016), 1661--1679, \href{https://arxiv.org/abs/1508.06624}{arXiv:1508.06624}.
\bibitem{loubenets} E.~R.~Loubenets, \emph{General lower and upper bounds under minimum-error quantum state discrimination}, Phys. Rev. A \textbf{105} (2022), 032410, \href{https://arxiv.org/abs/2105.06076}{arXiv:2105.06076}.
\bibitem{mcs} S.~Manna, A.~Chaturvedi and D.~Saha, \emph{Unbounded quantum advantage in communication complexity measured by distinguishability}, Phys. Rev. Research \textbf{6} (2024), 043269, \href{https://arxiv.org/abs/2401.12903}{arXiv:2401.12903}.
\bibitem{montanaro} A.~Montanaro, \emph{On the distinguishability of random quantum states}, Comm. Math. Phys. \textbf{273} (2007), 619--636, \href{https://arxiv.org/abs/quant-ph/0607011}{arXiv:quant-ph/0607011}.
\bibitem{newton} T.~Newton, \emph{The trine bound for quantum state discrimination: a sum-of-squares proof and a characterization of the maximizers}, Zenodo (13 December 2026), \href{https://doi.org/10.5281/zenodo.25167158}{doi:10.5281/zenodo.25167158}.
\bibitem{ns} M.~Nussbaum and A.~Szko\l a, \emph{An asymptotic error bound for testing multiple quantum hypotheses}, Ann. Statist. \textbf{39} (2011), 3211--3233.
\bibitem{ov} R.~O'Donnell and R.~Venkateswaran, \emph{The quantum union bound made easy}, Symposium on Simplicity in Algorithms (SOSA), 2022, 314--320, \href{https://arxiv.org/abs/2103.07827}{arXiv:2103.07827}.
\bibitem{qiu} D.~Qiu, \emph{Minimum-error discrimination between mixed quantum states}, Phys. Rev. A \textbf{77} (2008), 012328.
\bibitem{qiuli} D.~Qiu and L.~Li, \emph{Minimum-error discrimination of quantum states: bounds and comparisons}, Phys. Rev. A \textbf{81} (2010), 042329, \href{https://arxiv.org/abs/0812.2378}{arXiv:0812.2378}.
\bibitem{roedgaard} R.~B.~R\o dgaard, \emph{Strict monotonicity of universal candidate-list constants for quantum state discrimination}, 21 December 2026, \href{https://github.com/FSD-roedgaard/fsd-research/blob/v1.6.0/papers/candidate-list-discrimination/main.pdf}{github.com/FSD-roedgaard/fsd-research}.
\bibitem{roedgaard2} R.~B.~R\o dgaard, \emph{Quantum recovery from separating binary questions}, 15 December 2026, \href{https://github.com/FSD-roedgaard/fsd-research/blob/v1.6.0/papers/separating-questions/main.pdf}{github.com/FSD-roedgaard/fsd-research}.
\bibitem{sekeh} S.~Y.~Sekeh, B.~Oselio and A.~O.~Hero, \emph{Learning to bound the multi-class Bayes error}, IEEE Trans. Signal Process. \textbf{68} (2020), 3793--3807, \href{https://arxiv.org/abs/1811.06419}{arXiv:1811.06419}.
\bibitem{tyson} J.~Tyson, \emph{Two-sided estimates of minimum-error distinguishability of mixed quantum states via generalized Holevo--Curlander bounds}, J. Math. Phys. \textbf{50} (2009), 032106, \href{https://arxiv.org/abs/0907.2094}{arXiv:0907.2094}.
\bibitem{wang} X.~Wang, \emph{A unique qubit at an extremal discrimination boundary}, Zenodo (26 October 2026), \href{https://doi.org/10.5281/zenodo.23658848}{doi:10.5281/zenodo.23658848}.
\bibitem{weiner} M.~Weiner, \emph{Classical, quantum, and general probabilistic state-discrimination profiles}, \href{https://arxiv.org/abs/2609.17920}{arXiv:2609.17920} (2026).
\bibitem{xie} Y.~Xie, \emph{From quantum decoding to sharp subset bounds: a use case for extracted mathematical instruments}, Zenodo (17 October 2026), \href{https://doi.org/10.5281/zenodo.23441704}{doi:10.5281/zenodo.23441704}.
\bibitem{yates} B.~Yates, \emph{A sharp pairwise bound for the error of quantum state discrimination, with an application to center charges in lattice gauge theory}, Zenodo (22 December 2026), \href{https://doi.org/10.5281/zenodo.25551855}{doi:10.5281/zenodo.25551855}.
\bibitem{yates2} B.~Yates, \emph{An optimal union bound for noncommuting projections}, Zenodo (23 December 2026), \href{https://doi.org/10.5281/zenodo.25565967}{doi:10.5281/zenodo.25565967}.
\bibitem{ye} I.~Ye, \emph{Theorem 1 --- pairwise reduction}, a Lean version of the theorem of Lee and Lami, Prove2Me (8 December 2026), \href{https://prove2.me/theorems/3459eaf4-295f-58ca-a77b-f06b50f6a138}{prove2.me/theorems/3459eaf4-295f-58ca-a77b-f06b50f6a138}.
\bibitem{yinghuochong} yinghuochong (pseudonym), \emph{Proof of the Audenaert--Kittaneh multi-matrix trace inequality with sharp universal constant $c=1$}, 28 November 2026, \href{https://github.com/kadeee0711/research-notes/tree/main/quantum-information/2026-11-audenaert-kittaneh-qht-trace}{github.com/kadeee0711/research-notes}.
\bibitem{ykl} H.~P.~Yuen, R.~S.~Kennedy and M.~Lax, \emph{Optimum testing of multiple hypotheses in quantum detection theory}, IEEE Trans. Inform. Theory \textbf{21} (1975), 125--134.
\end{thebibliography}
\end{document}